\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Odd q-Zeta Values in Degree-Zero Donaldson-Thomas Theory of Local Surfaces},pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\D}{\mathcal D}
\newcommand{\kk}{\mathbf k}
\newcommand{\ee}{\mathbf e}
\newcommand{\LL}{\mathbf L}
\newcommand{\one}{\mathbf 1}
\newcommand{\lab}{[\theta_1\cdots\theta_r]}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\cL}{\mathcal L}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\PT}{\mathsf P}
\newcommand{\RT}{\mathsf R}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Odd $q$-Zeta Values in Degree-Zero Donaldson--Thomas Theory of Local Surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study connected generating series of tautological Chern characters in degree-zero Donaldson--Thomas theory on the total space of a line bundle over a smooth projective surface. For the torus scaling the fibers, each series is a linear combination of products of at most two odd $q$-zeta values or their derivatives. For $r$ insertions of total index $D$, the threefold weight is at most $D+r+2$. We express the dependence on the surface and the line bundles through intersection numbers. The calculation reduces to two coefficients of the affine vertex. We evaluate them by summing the contributions of plane partitions of order one and two along a hyperplane where two weights sum to zero.
\end{abstract}

\section{Introduction}

In degree-zero Donaldson--Thomas theory, a tautological insertion records a characteristic class of the sections of a bundle on a finite subscheme. Okounkov proposed that connected series of such insertions on threefolds admit expressions in odd $q$-zeta values and their derivatives, subject to bounds on weight and depth~\cite[\S3.4]{O}. We study the case in which a torus fixes a surface and scales the normal direction. The dimension of the fixed surface limits the number of factors in the answer to two, independently of the number of insertions.

\subsection{Connected series}
Let $S$ be a smooth complex projective surface, $K_S$ its canonical bundle and $M$ a line bundle on $S$. We consider the projection
\begin{equation*}
 p\colon X=\Tot_S(M)\longrightarrow S
\end{equation*}
and the torus $T=\C^\times$ acting by scalar multiplication on the fibers. We use rational equivariant cohomology, graded by complex degree, and identify each character with its first Chern class when using additive notation. Let $u$ denote the class of the weight-one representation, so the coefficient field after localization is $\Q(u)$. When $M=K_S$ the threefold has a natural holomorphic volume form. Fiber scaling acts nontrivially on this form.

For $n\ge0$ let $X^{[n]}=\Hilb^n(X)$ be the Hilbert scheme of length-$n$ subschemes of $X$. Write $[X^{[n]}]^{\vir}$ for the virtual class of dimension zero given by the Donaldson--Thomas obstruction theory of ideal sheaves. We integrate by virtual localization~\cite{GP,MNOP1}. The fixed locus is proper. Indeed, the connected torus fixes every point in the finite support of an invariant subscheme. The support therefore lies on the projective zero section, and the Hilbert--Chow morphism is proper.

For an equivariant line bundle $E$ on $X$, the tautological bundle $E^{[n]}$ has fiber $H^0(Z,E|_Z)$ at $[Z]$. For a line bundle $L$ on $S$ we give $p^*L$ the lift induced by the trivial action on $L$. For a vector bundle with Chern roots $x_\alpha$ we use $\ch_k=\sum_\alpha x_\alpha^k/k!$, with $\ch_0$ the rank.

Fix $r\ge1$, line bundles $\LL=(L_1,\ldots,L_r)$ on $S$ and a list $\kk=(k_1,\ldots,k_r)$ of nonnegative integers. Repetitions are allowed. Let $\ee_i$ denote the $i$th unit vector in $\mathbb Z^r$, and set
\begin{equation*}
 D=\sum_i k_i,\qquad w=D+r+2,\qquad
 K=c_1(K_S),\quad \mu=c_1(M),\quad \lambda_i=c_1(L_i).
\end{equation*}
Products of two divisor classes in numerical formulas denote their intersection numbers on $S$. Let $q$ be formal, and let $\boldsymbol\theta=(\theta_1,\ldots,\theta_r)$ be commuting markers satisfying $\theta_i^2=0$. Square brackets around a monomial denote extraction of its coefficient. Empty sums and products are zero and one, respectively. Define the marked partition function and the connected series by
\begin{align}
 \Zcal_X(\boldsymbol\theta)
 &=\sum_{n\ge0}(-q)^n
 \int_{[X^{[n]}]^{\vir}}
 \exp\bigg(\sum_i\theta_i\ch_{k_i}((p^*L_i)^{[n]})\bigg),\label{eq:Z}\\
 C_{X,\LL}^{\kk}
 &=\lab\log\Zcal_X(\boldsymbol\theta).\label{eq:C}
\end{align}
Here $X^{[0]}$ is a point and $E^{[0]}=0$, so the partition function has constant term one. For a nonempty list, division by $\Zcal_X(0)$ leaves~\eqref{eq:C} unchanged. The coefficient of $\theta_1\cdots\theta_r$ in $\Zcal_X(\boldsymbol\theta)/\Zcal_X(0)$ is the normalized moment. Expanding the exponential of the logarithm expresses this moment as a sum over set partitions of the labels, with one connected series per block.

\subsection{The filtration and the intersection formula}
Write $\D=q\,d/dq$. For integers $v\ge1$ and $j\ge0$ put
\begin{equation*}
 Z(2v+1)=\sum_{h\ge1}\frac{q^{vh}(1+q^h)}{(1-q^h)^{2v+1}},
 \qquad \wt_{\rm 3D}(\D^j Z(2v+1))=2v+1+j .
\end{equation*}
For integers $b\ge0$ and $a\ge1$, let $\mathcal V_b^{[a]}\subset\Q[[q]]$ be the rational span of products of exactly $a$ such factors with sum of weights at most $b$. The superscript counts factors in a presentation. We make no independence assumption. This is the threefold weight convention of~\cite[(8)--(10)]{O}, in which each differentiation adds one unit of weight.

\begin{mainthm}\label{thm:local}
There are universal series $A_\kk\in\mathcal V_w^{[1]}$ and
$B_\kk\in\mathcal V_w^{[1]}+\mathcal V_w^{[2]}$, with $B_\kk=0$ for $D<2$, such that
\begin{equation}\label{eq:local}
 u^{-D}C_{X,\LL}^{\kk}
 =K^2 B_\kk-(D+1)K(\mu-K) A_\kk
 -\sum_{i:k_i>0}K\lambda_i\,A_{\kk-\ee_i}.
\end{equation}
If $D=2$, the series $B_\kk$ also lies in $\mathcal V_w^{[1]}$.
\end{mainthm}

The proof concludes in Section~\ref{sec:bounds}. For $M=K_S$ the term with $A_\kk$ vanishes. For fixed $S,M$ the difference between the normalized series $u^{-D}C_{X,\LL}^{\kk}$ for any two choices of $\LL$ lies in $\mathcal V_{w-1}^{[1]}$. For the next examples take $M=K_S$ and every $L_i=\cO_S$, the trivial line bundle. Suppressing $X,\LL$, we obtain
\begin{align}
 u^{-2} C^{(2)} &=K^2 Z(5),&
 u^{-2} C^{(1,1)}&=K^2\D Z(5),\label{eq:two}\\
 u^{-3} C^{(3)} &=K^2\left(\tfrac12 Z(5)-\tfrac5{12}\D Z(5)
                         -\tfrac12 Z(3)^2\right).\label{eq:three}
\end{align}
If $K^2\ne0$, the product in~\eqref{eq:three} cannot be eliminated within weight six. Corollary~\ref{cor:depth} shows that this obstruction persists for every choice of $M$ and $L$.

Appending a rank insertion $\ch_0$ to a nonempty connected series applies $\D$. Indeed, the new marker $\theta$ multiplies the term of length $n$ by $e^{n\theta}$, which replaces $q$ by $qe^\theta$ before taking the logarithm.

\subsection{Equivariant line bundles and the depth bound}
Let $\mathbf E=(E_1,\ldots,E_r)$ be equivariant line bundles on $X$. Write $C_X^{\kk}(\mathbf E)$ for~\eqref{eq:C} with $E_i$ in place of $p^*L_i$. Put $c_i=c_i^T(T_X)$, $\Delta_X=c_1c_2-c_3$ and, for integers $a\ge1$, define
\[
 \mathfrak k_a=\left\{\int_X\gamma\Delta_X^a\ \middle|\ 
 \gamma\in H_T^*(X,\Q)\right\}\subset\Q(u).
\]
Only the integration uses localization. The class $\gamma$ belongs to unlocalized cohomology. Products of subspaces denote rational spans of products.
\begin{corollary}\label{cor:O}
For the fiber torus $T$ and any $T$-equivariant line bundles $E_1,\ldots,E_r$ on $X$,
\begin{equation*}
 C_X^{\kk}(\mathbf E)\in
 \mathfrak k_1\,\mathcal V_w^{[1]}+
 \mathfrak k_2\,\mathcal V_w^{[2]} .
\end{equation*}
In particular the weight and depth bounds of~\cite[Conjecture~3]{O} hold for the fiber action.
\end{corollary}
We separate the description of the linearizations from the geometric coefficient calculation.

\begin{lemma}\label{lem:pic}
Let $S$ be connected. For $a\in\mathbb Z$ write $\C_a$ for the one-dimensional representation $t\mapsto t^a$. Every $T$-linearized line bundle on $X$ is isomorphic to $p^*L\otimes\C_a$ for a unique weight $a$ and a unique isomorphism class of line bundles $L$ on $S$.
\end{lemma}
\begin{proof}
First forget the linearization. A line bundle on $X$ is trivial on the generic fiber $\mathbb A^1_{\C(S)}$, where $\C(S)$ is the function field. A trivializing section there gives a rational section on $X$ whose divisor has only vertical components. Each such prime divisor is $p^{-1}(D')$ for a prime divisor $D'$ on $S$. Indeed, its image has closure of dimension one since the fibers of $p$ have dimension one, and the inverse image of this closure is irreducible of dimension two. Since $S$ is smooth, these divisors on $S$ are Cartier. Thus every line bundle on $X$ is a pullback, and restriction to the zero section recovers $L$.

On $p^*L$ the ratio of any linearization to the natural one is a regular unit on $T\times X$. For fixed $t\in T$ it is constant on each affine-line fiber, hence determined by its restriction to the zero section. There it is constant on the connected projective surface $S$. The cocycle identity therefore makes the ratio a character of $T$, whose weight is uniquely determined by the action on the zero section.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:O}]
First assume that $S$ is connected and $E_i=p^*L_i$ with its natural lift. The normal Euler class of the zero section is $u+\mu$. We have
\begin{equation}\label{eq:Delta}
 \Delta_X|_S/(u+\mu)=-K(u+\mu-K).
\end{equation}
Indeed for roots $x,y$ of $T_S$ the left side is
$(x+y)(x+u+\mu)(y+u+\mu)/(u+\mu)$, and $(x+y)xy=0$.
Localization along the zero section now gives
\[
 \begin{aligned}
 \int_X\Delta_X&=-K(\mu-K),&
 \int_X p^*\lambda_i\,\Delta_X&=-uK\lambda_i,\\
 \int_X p^*K\,\Delta_X&=-uK^2,&
 \int_X\Delta_X^2&=u^3K^2 .
 \end{aligned}
\]
For the last equality the integrand on $S$ is $(u+\mu)K^2(u+\mu-K)^2$. Every higher power of $\Delta_X$ restricts to zero since $K^3=0$.

The spaces $\mathfrak k_a$ are $\Q[u]$-modules. In~\eqref{eq:local}, the coefficient of $A_\kk$ after multiplication by $u^D$ belongs to $\mathfrak k_1$ by the first integral. The other single-factor terms use the second and third integrals multiplied by $u^{D-1}$ up to sign, and occur only for $D\ge1$. Products of two factors are needed only for $D\ge3$. Their geometric coefficient $u^DK^2$ is then $u^{D-3}\int_X\Delta_X^2$.

By Lemma~\ref{lem:pic} it remains to allow integral weights $a_i$. For $E_i=p^*L_i\otimes\C_{a_i}$ we have
\begin{equation*}
 \ch_{k_i}(E_i^{[n]})
 =\sum_{j=0}^{k_i}\frac{(a_i u)^j}{j!}\,
 \ch_{k_i-j}((p^*L_i)^{[n]}).
\end{equation*}
Each marker is extracted exactly once, so the connected series is multilinear in the insertions. Each term has weight bound at most $w$, and multiplication by a power of $u$ preserves each $\mathfrak k_a$. If $S$ is disconnected, the character weights may be chosen separately on each component. The partition functions multiply over components, so the connected series add, and each component's image lies in $\mathfrak k_a$ by extension by zero.
\end{proof}

\subsection{Strategy and scope}
The proof separates the surface calculation from the arithmetic of the affine vertex, the series for $\C^3$ with three independent weights. Section~\ref{sec:red} uses the factor $\Delta_X$ and the dimension of the zero section to reduce~\eqref{eq:local} to two coefficients of this vertex. We first work on toric surfaces. We then give a deformation argument for del Pezzo surfaces and a universality argument for arbitrary projective surfaces using Nesterov's wall-crossing formula~\cite{N}.

Okounkov proposed expanding the vertex along a hyperplane where two weights sum to zero~\cite[\S\S3.5--3.6]{O}. The slice calculation of Maulik, Nekrasov, Okounkov and Pandharipande~\cite[\S4.4]{MNOP2} determines the order of a plane partition in this expansion. Section~\ref{sec:first} evaluates the first coefficient using stacks of identical hooks. The second coefficient requires both the variation of these stacks and configurations with two strips. For a different residue description of degree-zero Donaldson--Thomas descendants, see~\cite[Theorem~1.0.4 and the discussion following it]{Ob}.

Sections~\ref{sec:pairs} and~\ref{sec:correct} compute the second coefficient by nested residues. When the heights coincide, the contours introduce double poles with no corresponding plane partitions. We subtract their residues before taking a limit. Section~\ref{sec:arith} removes the order constraint on the heights by changing the base point in a residue and conjugating partitions with two distinct part sizes. The terms on the diagonal enter the single-factor part of the answer. Section~\ref{sec:bounds} proves the weight estimates and evaluates the first examples.

All statements concern zero-dimensional subschemes and the fiber action. In particular, even for $M=K_S$ we keep the fiber parameter $u$ throughout. Numbered results and equations in the references are cited according to the linked versions.

\section{Reduction to two coefficients of the vertex}\label{sec:red}

\subsection{The reduced affine vertex}
Let the three-dimensional coordinate torus act on $\C^3$. Denote the weights of the coordinate \emph{functions} by $a,b,c$ and the corresponding multiplicative characters by $A,B,W$. The tangent weights are $-a,-b,-c$. Let $\sigma_i$ denote the elementary symmetric polynomial of degree $i$ in $a,b,c$. Put
\begin{equation*}
 \Delta=\sigma_1\sigma_2-\sigma_3=(a+b)(a+c)(b+c),\qquad
 \delta=\Delta/\sigma_3 .
\end{equation*}
Use this torus and the trivial lines on $\C^3$ in~\eqref{eq:Z}--\eqref{eq:C}, and call the connected series $G_\kk(a,b,c)$. Here the torus-fixed ideals are monomial ideals. Their standard monomials form a plane partition $\pi$, a finite order ideal in $\mathbb Z_{\ge0}^3$ for the coordinatewise order. Write $|\pi|$ for the number of boxes and $*$ for inversion of all characters. The character $Q_\pi$ of the quotient, virtual tangent character $V_\pi$, and inverse Euler weight $w_\pi$ are given by~\cite[\S4, (11)]{MNOP1}
\begin{align}
 Q_\pi &=\sum_{(i,j,l)\in\pi}A^i B^j W^l,\nonumber\\
 V_\pi&=Q_\pi-\frac{Q_\pi^*}{ABW}
 +Q_\pi Q_\pi^*\frac{(1-A)(1-B)(1-W)}{ABW},\label{eq:V}\\
 w_\pi&=\prod_{i,j,l}(ia+jb+lc)^{-[A^i B^j W^l]V_\pi}.\nonumber
\end{align}
In the last product we use the integer triples with nonzero multiplicity after collecting terms. The trivial character has multiplicity zero. Write $\one$ for an indicator and $[1]$ for the constant character coefficient. For a box $v=(v_1,v_2,v_3)$ the order ideal property gives
\[
 [1](1-A^{-1})(1-B^{-1})(1-W^{-1})Q_\pi Q_\pi^*
 =\sum_{v\in\pi}\prod_{\alpha=1}^3(1-\one_{v_\alpha>0})
 =\one_{\pi\ne\varnothing}.
\]
This cancels the constant term of $Q_\pi$ in~\eqref{eq:V}. Put
$f(x)=\sum_i\theta_i x^{k_i}/k_i!$. The vertex partition function is
\begin{equation}\label{eq:vertex}
 \Zcal=\sum_{\pi}(-q)^{|\pi|} w_\pi
 \exp\bigg(\sum_{(i,j,l)\in\pi}f(ia+jb+lc)\bigg),
 \qquad G_\kk=\lab\log\Zcal .
\end{equation}

\begin{lemma}\label{lem:poly}
We have $G_\kk=\delta P_\kk$ where every coefficient of $P_\kk$ is a symmetric polynomial in $a,b,c$, homogeneous of degree $D$.
\end{lemma}
\begin{proof}
Temporarily use tangent weights $x,y,z$. Give $\PP^1\times\C^2$ the product action with weights $x,-x$ at the two poles of $\PP^1$ and weights $y,z$ on $\C^2$. The fixed ideals split according to support. The trace-free deformation complex is zero away from the support and splits over the two poles, while the tautological bundles split as direct sums. The marked partition functions therefore multiply, and their logarithms add.

Increase $k_1$ by one and use the pullback of $\cO_{\PP^1}(l)$ for its line, with $l$ an integer. Twist the lift with weights $0,-lx$ by the character of weight $lx$ to get weights $lx,0$. Every $q$-coefficient of the connected series lies in $\Q(y,z)[x]$. To see this, compose Hilbert--Chow with the proper map to $\operatorname{Sym}^n\C^2$ and embed the latter equivariantly in a representation using generators of its coordinate ring of positive total degree, homogeneous in the two coordinate degrees. Their weights are nonzero and depend only on $y,z$. Pushing the inserted virtual class forward before localization leaves only the Euler class of that representation in the denominator. This argument also applies to integrals with any subset of the labels, so the assertion survives the formal logarithm.

Dependence on $l$ is polynomial, hence interpolation gives the same conclusion for the coefficient of $l$. At the first pole the factor $e^{lx}$ in the Chern character contributes $x\ch_{k_1}$ to that coefficient, and the second pole gives zero. Thus $xG_\kk(-x,-y,-z)$ has no denominator depending on $x$. By permutation, each irreducible denominator factor involving a given weight can only be that weight to the first power. It follows that $abcG_\kk$ has polynomial coefficients.

Lemma~\ref{lem:strip} below, which follows directly from~\eqref{eq:V}, shows that every nonempty partition contributes a term vanishing when any pair of weights sums to zero. This is also the order calculation in~\cite[\S4.4, Lemma~4 and (12)]{MNOP2}. Each term of positive $q$-degree in the logarithm retains this vanishing. The three pair sums are distinct linear factors, so $\Delta$ divides $abcG_\kk$. Symmetry follows by permuting coordinates. The character $V_\pi$ has rank zero by~\eqref{eq:V}, so $w_\pi$ has degree zero and the insertions give precisely degree $D$.
\end{proof}

In the polynomial ring $\Q[\sigma_1,\sigma_2,\sigma_3]$ the exponent of an omitted generator in a coefficient extraction is zero. Define the two scalar series in function weights, and their counterparts in tangent weights, by
\begin{equation}\label{eq:AB}
 \widehat A_\kk=[\sigma_1^D]P_\kk,\qquad
 \widehat B_\kk=[\sigma_1^{D-2}\sigma_2]P_\kk,\qquad
 (A_\kk,B_\kk)=(-1)^D(\widehat A_\kk,\widehat B_\kk).
\end{equation}
A coefficient with a negative exponent is zero. Negating the three weights leaves $\delta$ unchanged and multiplies $P_\kk$ by $(-1)^D$, which explains the last sign.

\subsection{Integration on a toric surface}

\begin{proposition}\label{prop:toric}
Formula~\eqref{eq:local} holds on a smooth projective toric surface.
\end{proposition}
\begin{proof}
Choose lifts of $M,L_i$ to the base torus, and add the independent fiber scaling. In this paragraph use $x,y$ for the equivariant tangent roots of $S$ and $\mu,\lambda_i$ for the lifted first Chern classes. The roots of $T_X$ along $S$ are $x,y,u+\mu$. Denote the multi-index of nonnegative shifts by $\mathbf j=(j_1,\ldots,j_r)$, write $|\mathbf j|=\sum_i j_i$, and use componentwise subtraction. By localization on $S$ the sum of connected vertex contributions is the integral over $S$ of
\begin{equation}\label{eq:push}
 \frac{\Delta_X|_S}{u+\mu}\,
 \sum_{0\le j_i\le k_i}
 \bigg(\prod_i\frac{\lambda_i^{j_i}}{j_i!}\bigg)
 P_{\kk-\mathbf j}(-x,-y,-u-\mu).
\end{equation}
Indeed, the Euler denominator $xy$ on $S$ completes the denominator of $\delta$. Tensoring the tautological character at a fixed point by the fiber of $L_i$ multiplies its Chern character by $e^{\lambda_i}$. Extracting the prescribed degrees gives the sum over $\mathbf j$ by multilinearity. Here $\Delta_X$ uses the full action. We may forget the base torus after integration. Equivalently, first localize for the fiber torus on its proper fixed locus and then for the base torus. In~\eqref{eq:push}, $1/(u+\mu)$ is regular at zero base parameters since $u$ is independent.

After forgetting the base action, the first factor is $-uK-K(\mu-K)$ by~\eqref{eq:Delta}. Thus the second factor is needed only in surface degrees zero and one. The elementary symmetric polynomials of the tangent roots reduce in these degrees to $u+\mu-K,-uK,0$, respectively. For $\mathbf j=0$, equation~\eqref{eq:AB} gives the contribution
\begin{equation*}
 A_\kk\big(u^D+D u^{D-1}(\mu-K)\big)-u^{D-1}K B_\kk .
\end{equation*}
Here and below terms multiplied by $D$ vanish if $D=0$. The terms with $|\mathbf j|=1$ contribute $u^{D-1}\sum_{i:k_i>0}\lambda_i A_{\kk-\ee_i}$, since each $\lambda_i$ already has surface degree one. Larger shifts contribute nothing. Multiplying by the first factor and keeping degree two gives~\eqref{eq:local}. In particular, the coefficient $D+1$ comes from the linear term of $(u+\mu-K)^D$ and the degree-two term of the first factor.
\end{proof}

\subsection{A direct argument for del Pezzo surfaces}
For a del Pezzo surface one can pass from Proposition~\ref{prop:toric} to~\eqref{eq:local} by deformation alone. We give the argument since a specialization to a toric surface may leave the Fano locus.

\begin{lemma}\label{lem:deform}
For a smooth projective family of surfaces over a smooth connected quasi-projective base, equipped with line bundles $M,L_1,\ldots,L_r$ on the total space, the coefficients of~\eqref{eq:Z} for the local surfaces are constant on the base.
\end{lemma}
\begin{proof}
First assume the fibers are connected. Write $\mathcal S\to B$ for the family. Compactify the total space of $M$ by the projective bundle of lines in $\cO_{\mathcal S}\oplus M$. The zero section has normal line $M$, and scaling the second summand fixes both the zero and infinity sections. On the relative Hilbert scheme of points of this smooth projective threefold family, use the relative fixed-determinant ideal sheaf obstruction theory~\cite[Theorem~4.1 and Corollary~4.3]{HT}. It is equivariant under fiber scaling by~\cite[Theorem~4.3]{R}, since $T$ is reductive and the universal ideal is equivariant.

To check the amplitude, on each threefold fiber the universal ideal restricts to a rank-one ideal sheaf with trivial determinant. Endomorphisms are scalar. A map to its canonical twist is multiplication by a canonical section, since it is so off the finite support and the section extends across that support by smoothness. Thus the trace-free endomorphism and, by Serre duality, trace-free top Ext groups vanish. This gives the required two-term amplitude.

The fixed locus is projective over $B$. The universal finite flat family on this locus decomposes into open and closed parts supported on the two fixed sections, because the two supports are disjoint and exhaust its underlying space. Their lengths are locally constant. Retain the union of components on which the length at infinity is zero. This is the fixed locus for the open threefold. The tautological bundles restrict to the original bundles there, and the trace-free complex restricts to the original obstruction theory since it vanishes away from the universal subscheme.

The fixed summand gives a relative perfect obstruction theory by the proof of~\cite[Proposition~1]{GP}, using relative differentials since the action on the base is trivial. In this setting the Hilbert scheme admits a relative equivariant projective embedding. The perfect complexes admit equivariant locally free resolutions, and their fixed and moving parts commute with restriction to a fiber. The inclusion of a point in the smooth base is regular. The pullback formula~\cite[Proposition~7.2]{BF} therefore identifies the refined pullback of the relative virtual class on the fixed locus with the fixed virtual class of the fiber. The tautological classes and the inverse Euler class of the moving summand restrict as well. Proper pushforward commutes with refined pullback. Hence the integral is the restriction of a localized equivariant class on $B$. Only the part of ordinary degree zero survives at a point, and it is constant on $B$.

For disconnected fibers, the connected components of a smooth proper family separate after a finite \'etale base change, by Stein factorization. The partition functions multiply over the components. Constancy follows on a connected cover separating them, and hence on the original base.
\end{proof}

By the classification recalled after~\cite[Theorem~3.8]{DI}, a smooth del Pezzo surface is $\PP^1\times\PP^1$ or a blowup of $\PP^2$ in at most eight points. For the latter start with $\PP^2$ over a point. Given a smooth family $Y\to B$, use $Y$ as the new base and blow up the diagonal section of $Y\times_B Y\to Y$. Iteration gives a smooth family over a smooth connected base, allowing infinitely near centers. It contains the given surface and also a toric surface obtained by choosing torus-fixed centers at every step. All the lines extend by using the pullback of a line on $\PP^2$ and total transforms of exceptional divisors. Their intersections and the canonical intersections are constant. Lemma~\ref{lem:deform} and Proposition~\ref{prop:toric} give~\eqref{eq:local} in this case.

\subsection{Arbitrary smooth projective surfaces}

We need a form of universality that also applies to a disjoint union with different surfaces on its components. Put $\eta_0=\mu$, $\eta_i=\lambda_i$ for $1\le i\le r$, and let $\nu$ be the vector
\[
 \left(K^2,\ \int_Sc_2(T_S),\ (K\eta_i)_{0\le i\le r},\
             (\eta_i\eta_j)_{0\le i\le j\le r}\right).
\]
On a disjoint union use the sums of the corresponding entries over all components.

\begin{lemma}\label{lem:universal}
For fixed $\kk$, each coefficient of~\eqref{eq:Z} is a universal polynomial in the entries of $\nu$ over $\Q(u)$.
\end{lemma}
\begin{proof}
For a connected surface the required dependence follows from~\cite[\S2.1 and Corollary~5.3]{N}. We explain the reduction to that setting and prove the assertion for the total vector. Let $\mathcal I$ be the universal ideal on $X\times X^{[n]}$, with projections $\pi_1,\pi_2$ to the two factors. For a class $\gamma$ on $X$ and $j\ge3$ write
\[
 \tau_j(\gamma)=(\pi_2)_*\big(\ch_j(\mathcal I)\pi_1^*\gamma\big).
\]
In positive degrees the Chern character of the ideal is the negative of that of the universal quotient, which has proper support over $X^{[n]}$. The quotient is finite flat over the base and the threefold is smooth, so it is perfect. Its Chern character starts in degree three. Indeed, after pullback to any test cycle on the base the support is still finite over the cycle, whereas taking the product with $X$ raises dimension by three. Thus components of smaller codimension act by zero. The same argument applies on equivariant approximations. With $\operatorname{td}$ denoting the Todd class and bracket subscripts denoting complex degree, relative Riemann--Roch gives
\begin{equation*}
 \ch_k((p^*L)^{[n]})
 =-\sum_{j=3}^{k+3}\tau_j\big([e^{p^*c_1(L)}\operatorname{td}(T_X)]_{k+3-j}\big).
\end{equation*}
For $n>0$, Nesterov's wall-crossing formula~\cite[Corollary~5.2 and \S10.7]{N} expresses integrals of these descendents as a finite sum of integrals on ordered Fulton--MacPherson spaces of points of $X$. It applies here because $X$ is smooth and quasi-projective with projective fixed locus. Each mark carries a positive length and a subset of the labels, possibly empty. The lengths sum to $n$ and the subsets partition the labels. On a disjoint union the formula follows by distributing the lengths and labels among components. For a fixed assignment of the marks the configuration space is a product, since diagonals between distinct components are empty. If component $i$ receives $b_i$ marks and $b=\sum_i b_i$, there are $b!/\prod_i b_i!$ interleavings. This converts the factor $1/b!$ in the ordered formula into the product of the factors $1/b_i!$.

We describe the classes on these spaces before localization. Each mark has a class $\psi$ equal to the sum of the boundary divisors containing the mark in their indexing set~\cite[\S3.2]{N}. The local factor in~\cite[Proposition~4.1 and Theorem~5.1]{N} is obtained from an affine integral by shifting each tangent weight by an auxiliary variable $z$, multiplying by the product of the shifted roots and by the insertions at the mark, and substituting $z=-\psi$ in the polynomial part at infinity. The affine integral has only coordinate poles. Indeed, Hilbert--Chow followed by the map to $(\operatorname{Sym}^n\mathbb A^1)^3$ recording the three coordinate multisets is proper. The latter map from $\operatorname{Sym}^n\mathbb A^3$ is finite because each coordinate before taking the quotient is integral over the target ring. The target is an affine representation with weights multiples of the coordinate weights. Pushing forward there proves the pole assertion. With $\binom{\alpha}{l}=\prod_{i=0}^{l-1}(\alpha-i)/l!$, the expansion of $(z+x)^{-a}$ for $a>0$ is $\sum_{l\ge0}\binom{-a}{l}x^l z^{-a-l}$. The polynomial part at infinity therefore has symmetric polynomial coefficients in the tangent roots. It follows that the integrands involve only classes from the factors and boundary divisors.

For $b$ marks, push the integrands down to $X^b$ by reversing the diagonal blowups. One may take the blowup order obtained by increasing the $b$ weights in the weighted Fulton--MacPherson construction from small positive values to one, crossing one wall at a time~\cite[\S3.2]{P}. For $I\subset\{1,\ldots,b\}$ with $|I|\ge2$, the diagonal indexed by $I$ identifies the points with labels in $I$. Its original normal bundle is pulled back from $(T_X)^{\oplus(|I|-1)}$. The blowup relations in~\cite[Lemmas~2.1, 3.1 and Theorem~3.3(ii)]{P} give a monic degree-$c$ relation for the exceptional class of a center of codimension $c$. Indeed the original Chern polynomial is a product of pair-diagonal polynomials along a tree on $I$. A previous blowup either leaves this polynomial unchanged or shifts its variable by an exceptional class. Its coefficients thus involve only earlier boundary classes, diagonals and tangent Chern classes. These relations hold equivariantly by applying the relative construction of~\cite[\S1.1]{P} over smooth approximations to the torus classifying space. Earlier boundary divisors pull back since no new center is contained in them. Reducing the exceptional exponent below $c$ suffices, since each positive power below $c$ pushes to zero by the projective bundle formula on the exceptional divisor.

On $X^b$ write multiple diagonals as transverse products of pair diagonals. In each connected component of the resulting graph on the marks, impose first the equalities of a spanning tree. Every other edge contributes $c_3(T_X)$ by self-intersection. Let $R$ range over polynomials in the tangent Chern classes and the pulled-back divisor classes. The resulting integrals are products of numbers of the form
\[
 \int_X R=\int_S\frac{R|_S}{u+\mu},\qquad
 \frac1{u+\mu}=\frac1u-\frac{\mu}{u^2}+\frac{\mu^2}{u^3}.
\]
Each graph component ranges independently over the entire union. Since $T_X|_S=T_S\oplus M$ with weight one on $M$, the surface degree-two part is a linear combination of the entries of the total vector $\nu$. This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:all}
Formula~\eqref{eq:local} holds for every smooth projective surface.
\end{proposition}
\begin{proof}

By Lemma~\ref{lem:universal} the connected coefficients also depend only on $\nu$ and $u$. They are additive on disjoint unions by the logarithm. The vectors of $\PP^2$ with lines of degrees $l_0,\ldots,l_r$ have entries
$(9,3,-3l_i,l_il_j)$. Together with $(8,4,0,\ldots,0)$ from $\PP^1\times\PP^1$ with trivial lines, they span the rational vector space of all such tuples of numbers. Indeed, a linear functional vanishing on the first family gives an identically zero polynomial in the $l_i$. Comparing the linear and quadratic terms leaves just the first two coordinates, and the two constant vectors are independent on these.

Clearing denominators in such a spanning expression and moving negative terms across the equality gives two disjoint unions with the same total vector. One consists of a positive number of copies of the given surface together with toric surfaces, the other entirely of toric surfaces. The connected series agree for the two unions. Formula~\eqref{eq:local} is linear in $\nu$ and holds for every toric term by Proposition~\ref{prop:toric}. Subtracting those terms and dividing by the number of copies proves the assertion.
\end{proof}

\section{Strips and the first coefficient}\label{sec:first}
By homogeneity we may normalize the third function weight to one. Set $(a,b,c)=(t,s-t,1)$, so $s=a+b$. Expand first in $s$ over $\Q(t)$, with the square-zero markers adjoined. Limits in $t$ will be taken only after summing all terms required at a given $q$-degree and marker. The elementary symmetric functions are
\[
 \sigma_1=1+s,\qquad \sigma_2=-t^2+(1+t)s,\qquad
 \sigma_3=-t^2+ts .
\]
Expanding $\delta$ gives
\begin{equation*}
 \delta=s\delta_1+s^2\delta_2+O(s^3),\qquad
 \delta_1=1-t^{-2},\qquad \delta_2=-t^{-3}-t^{-2}.
\end{equation*}
By Lemma~\ref{lem:poly}, $P_\kk(t,-t,1)$ is even and regular in $t$. At $t=0$ the three generators specialize to $1+s,s,0$. Their constant and linear terms therefore give
\begin{equation}\label{eq:axis}
 \widehat A_\kk=P_\kk(0,0,1),\qquad
 D\widehat A_\kk+\widehat B_\kk=\lim_{t\to0}[s]P_\kk(t,s-t,1).
\end{equation}
In particular the second quantity requires the coefficient of $s^2$ in the logarithm. We first determine which plane partitions can contribute.

\subsection{Orders and diagonal contents}
For a horizontal partition, the content of a box is its first coordinate minus its second. Let $d_i$ count the boxes of content $i\in\mathbb Z$, and put $b_i=\max(0,-i)$, $H_i=b_i+d_i$, $\epsilon_i=H_i-H_{i+1}$. The boxes of content $i$ are $(i+j,j)$ for $b_i\le j<H_i$. Decreasing the first or second coordinate of a box gives the two conditions $H_i\ge H_{i+1}\ge H_i-1$, equivalent to the Young diagram condition. Thus $\epsilon_i$ is zero or one.

We use $[p,v)$ for the integers $p,p+1,\ldots,v-1$ when $p<v$ are integers. Adjoining a box at each content of $[p,v)$ increases $H_i$ by one there. This is possible exactly when $\epsilon_{p-1}=1$ and $\epsilon_{v-1}=0$, and it exchanges those two values. We call such an addition a strip. Read the horizontal slices of $\pi$ from top to bottom, starting with the empty partition. A jump at height $h\ge1$ means a strict increase of the partition from third coordinate $h$ to $h-1$. The diagonal length of a shape is $d_0$, and a nonempty shape of diagonal length one is a hook.

\begin{lemma}\label{lem:strip}
Write $d_{i,j}$ for the content counts of the horizontal slice at third coordinate $j\ge0$ and put $e_{i,j}=d_{i,j}-d_{i,j+1}$. The order of the inverse Euler weight in $s$ is
\begin{equation}\label{eq:order}
 \operatorname{ord}_{s=0}w_\pi
 =\tfrac12\sum_{i\in\mathbb Z,\,j\ge0}(e_{i,j}-e_{i+1,j})^2 .
\end{equation}
At order one the partition consists of $h$ copies of a single hook. At order two, there are either two successive strip additions at different heights, starting with the higher strip, or one jump from the empty partition to a shape of diagonal length two. In the first case the vanishing weights contribute $s^2$ to $w_\pi$ and in the second they contribute $2s^2$.
\end{lemma}
\begin{proof}
We refine the constant-term calculation of~\cite[\S4.4, Lemma~4 and (12)]{MNOP2} to keep the individual vanishing weights. Let $Q_j$ be the character of slice $j$ in the variables $A,B$, set $E=AB$ and $B_0=(1-A^{-1})(1-B^{-1})$. Substitute $B=E/A$, treating $A,E,W$ as independent characters. A monomial $A^iE^lW^j$ has weight $it+ls+j$, which vanishes at $s=0$ for generic $t$ exactly when $i=j=0$. We therefore need $[A^0W^0]V_\pi$, retaining the powers of $E$. By~\eqref{eq:V},
\begin{equation*}
 [W^0]V_\pi=\sum_{j\ge0}(Q_j-Q_{j+1})(1-B_0Q_j^*).
\end{equation*}
For one slice $Q$, expanding with $B=E/A$ gives
\begin{equation}\label{eq:bit}
 [A^{-i}](1-B_0 Q^*)=E^{-H_i}(\epsilon_{i-1}-\epsilon_i).
\end{equation}
Indeed $[A^{-i}]Q^*=(E^{-b_i}-E^{-H_i})/(1-E^{-1})$. Multiplication by $(1-A^{-1})(1-A/E)$ and the two possible values of each $\epsilon_i$ give~\eqref{eq:bit}. For content $i$ the new boxes in the difference of slices $j$ and $j+1$ occupy the last $e_{i,j}$ positions of the diagonal in slice $j$. Their contribution to $[A^0W^0]V_\pi$ is therefore
\[
 (\epsilon_{i-1}-\epsilon_i)\sum_{\ell=1}^{e_{i,j}} E^{-\ell},
\]
using the bits of slice $j$. All these exponents are strictly negative.

At $E=1$ the last difference of bits is $\one_{i=0}+d_{i-1}-2d_i+d_{i+1}$. Write $\nabla d_i=d_i-d_{i+1}$, $d_{\bullet,j}=(d_{i,j})_{i\in\mathbb Z}$ and similarly for $e$. Use the dot product and squared norm of finitely supported sequences. Summing by parts in $i$ and then telescoping in $j$ gives the following multiplicity in $V_\pi$.
\begin{equation*}
 d_{0,0}-\sum_j\langle\nabla e_{\bullet,j},\nabla d_{\bullet,j}\rangle
 =d_{0,0}-\tfrac12\|\nabla d_{\bullet,0}\|^2
 -\tfrac12\sum_j\|\nabla e_{\bullet,j}\|^2 .
\end{equation*}
For the second equality use $2\langle v-w,v\rangle=\|v\|^2-\|w\|^2+\|v-w\|^2$ on consecutive gradients. The first two terms on the right cancel because the counts rise to $d_{0,0}$ and fall back to zero by steps of size zero or one. The inverse Euler class reverses the sign of the multiplicity, giving~\eqref{eq:order}.

A nonzero sequence $e_{\bullet,j}$ has at least two nonzero integer differences. Its contribution to~\eqref{eq:order} equals one precisely for the indicator of one interval. If there is just one jump, its contribution is the diagonal length of the resulting shape, by the same rise and fall count. This gives the stated classification. In a strip addition each new box has second coordinate $H_i-1$ in the resulting shape, hence the diagonal character is
$E^{-1}\sum_{p\le i<v}(\epsilon_{i-1}-\epsilon_i)=-E^{-1}$.
For one jump of diagonal length two, summing over boxes at distances one and two from the upper boundary gives
\begin{equation*}
 \sum_{\ell=1}^2 E^{-\ell}\sum_{i:d_i\ge\ell}(\epsilon_{i-1}-\epsilon_i)
 =-E^{-1}-E^{-2}.
\end{equation*}
Each interval $\{i:d_i\ge\ell\}$ starts with a rise and ends with a fall, so the inner sum is $-1$. A term $-E^{-\ell}$ in the character contributes $-\ell s$ to the inverse Euler weight. Two separate jumps thus give $(-s)^2$, while a single jump of diagonal length two gives $(-s)(-2s)$.
\end{proof}

\subsection{One stack}
For positive integers $h,m$ and an auxiliary variable $x$, put
\begin{align*}
 C_h(x)&=\sum_{j=0}^{h-1}f(x+j),&
 g_h(x)&=\frac{x+h}{x}\exp C_h(x),\\
 G_{m,h}(x)&=\prod_{i=0}^{m-1}g_h(x-it),&
 a_{m,h}&=\frac1{m^2t^2}-\frac1{h^2}.
\end{align*}
For a hook of size $m$ write $r_0$ for the arm length and $l=m-1-r_0$ for the leg length. Its contents run from $-l$ to $r_0$. For the stack of $h$ copies of this hook let $W_j=[s^j]((-1)^{mh}w_\pi)$ for $j=1,2$ and write $I(s)$ for its exponential insertion in~\eqref{eq:vertex}. In particular $I(0)=\exp(\sum_{i=-l}^{r_0}C_h(it))$. We use $\Res_{x=x_0}$ for the coefficient of $(x-x_0)^{-1}$ in the indicated expression.

\begin{lemma}\label{lem:hook}
For a stack of $h$ copies of this hook,
\begin{equation}\label{eq:hook}
 W_1 I(0)=
 \frac{h^2/(mt)^2-1}{h}
 \prod_{\substack{-l\le i\le r_0\\i\ne0}}\frac{it+h}{it}\ I(0)
 =a_{m,h}\Res_{x=r_0t}G_{m,h}(x).
\end{equation}
\end{lemma}
\begin{proof}
Recall $B_0=(1-A^{-1})(1-B^{-1})$. Let $Q$ be the hook character $1+\sum_{j=1}^{r_0} A^j+\sum_{j=1}^l B^j$ and $V_0=Q-B_0 QQ^*$. With $S_h=\sum_{j=0}^{h-1}W^j$, identity~\eqref{eq:V} gives
$V_\pi=V_0 S_h-(ABW)^{-1}V_0^* S_h^*$.
Write $\langle v\rangle$ for a formal weight and list the \emph{negatives} of the weights of $V_0$, with their multiplicities. Multiplying out gives
\begin{align}
 -\langle s\rangle+\langle mt-ls\rangle+\langle -mt+(l+1)s\rangle&
 +\sum_{j=1}^{r_0}(\langle jt\rangle+\langle s-jt\rangle-\langle s+jt\rangle)\nonumber\\
 &+\sum_{j=1}^{l}(\langle j(s-t)\rangle+\langle s-j(s-t)\rangle-\langle s+j(s-t)\rangle).\label{eq:list}
\end{align}
To check the expansion, use $(1-A^{-1})(1-B^{-1})Q^*=1-A^{-r_0-1}(1-B^{-1})-B^{-l-1}(1-A^{-1})-(AB)^{-1}$. Multiply its complement by $Q$ and invert characters. For a term $\langle v\rangle$ the weights contributed to $V_\pi$ by the two summands in the formula with $S_h$ are $-v+j$ and $v-j-1-s$ with opposite multiplicities. As the virtual rank of $V_0$ is $m$, their inverse Euler ratios incorporate the sign $(-1)^{mh}$ by assigning each $\langle v\rangle$ the factor
\begin{equation*}
 b_h(v,s)=\prod_{j=0}^{h-1}\frac{v-j-1-s}{v-j}.
\end{equation*}
The term $-\langle s\rangle$ gives $b_h(s,s)^{-1}=-s\prod_{j=1}^{h-1}(1-s/j)/h$. All other terms use $b_h(v,0)=(v-h)/v$. The two corner weights give $1-h^2/(mt)^2$. In each arm or leg triple two factors cancel, leaving $(it+h)/(it)$ for the corresponding nonzero content $i$. This proves the first equality of~\eqref{eq:hook}. At $x=r_0t$ the central factor in $G_{m,h}$ has residue $h\exp C_h(0)$, and the remaining factors evaluate at the other contents. Since $ha_{m,h}=(h^2/(mt)^2-1)/h$, the residue gives the second equality.
\end{proof}

Let $F$ be the unique polynomial satisfying $F(0)=0$ and $F(x+1)-F(x)=f(x)$. Existence and uniqueness follow by taking successive differences of powers, and $[\theta_i]F$ has degree $k_i+1$. In particular $C_h(x)=F(x+h)-F(x)$. Put $V(x)=\log x+F(x)$ and $V_j'=V'(x+j)$. Define
\begin{equation}\label{eq:U}
 U(h,m;x)=\frac{\exp\big(m(V(x+h)-V(x))\big)}m=\frac{g_h(x)^m}{m}.
\end{equation}
Here primes are derivatives in the displayed argument. We use $\log x$ only through its derivative and the expansion of $\log(1+h/x)$ at infinity. Define $\Tr H=[x^{-1}]H(x)$ in the Laurent expansion at infinity. This is the negative of the usual residue of $H(x)\,dx$ at infinity. It equals $\Res_{x=0}H$ when $H$ is a Laurent polynomial, in particular for each marker coefficient of $U(h,m;x)$ at positive integers $h,m$. This equality need not hold for a shifted rational function. A residue or $\Tr$ applies to the entire following product unless brackets indicate otherwise.

\begin{proposition}\label{prop:A}
We have
\begin{equation}\label{eq:A}
 \widehat A_\kk=-\lab\sum_{h,m\ge1}q^{hm}\Tr\frac{U(h,m;x)}{m}.
\end{equation}
\end{proposition}
\begin{proof}
Only a single stack survives in $[s]\log\Zcal$, since every nonempty partition contributes positive order in $s$. For fixed $m,h$, summing~\eqref{eq:hook} over all arms sums the residues at $0,t,\ldots,(m-1)t$. Write this sum as a counterclockwise circle integral divided by $2\pi\mathrm i$ (here $\mathrm i^2=-1$), with fixed radius $0<r_x<1/4$ and $(m-1)|t|<r_x$ as $t\to0$. On the circle $G_{m,h}(x)$ converges uniformly in each marker coefficient to $g_h(x)^m$, and $a_{m,h}/\delta_1\to-1/m^2$. Since $\lab[s]\log\Zcal=\delta_1P_\kk(t,-t,1)$, the limit in~\eqref{eq:axis} gives~\eqref{eq:A}. At every fixed $q$-degree only finitely many rational functions occur in this limit and in the contour limits below.
\end{proof}

\section{The two-strip contribution}\label{sec:pairs}

We turn to the order-two terms of the logarithm. For strips of lengths $m,n\ge1$ and heights $h\ge k\ge1$ put $u_1=mt$, $u_2=nt$. Define the two rational functions of $d$
\begin{equation*}
 \rho(d)=\frac{d(d+h-k)}{(d-k)(d+h)},\qquad
 \mathcal T(d)=\frac{\rho(d)\rho(d-u_1+u_2)}
 {\rho(d-u_1)\rho(d+u_2)} .
\end{equation*}
Both functions depend on the heights, and the second also depends on $m,n,t$. For a fixed coefficient $[q^N]$, choose radii $0<r_x<r_y<1/4$ with $N|t|\ll r_x\ll r_y$. For an integrand $H$ define
\[
 \mathcal R_{x,y}H=\frac1{(2\pi\mathrm i)^2}
 \oint_{|y|=r_y}\oint_{|x|=r_x} H(x,y)\,dx\,dy ,
\]
with both circles counterclockwise. The $x$-integral is taken first. Consider
\begin{equation}\label{eq:pair}
 \mathcal P=\sum_{\substack{m,n\ge1\\ h\ge k\ge1}}
 \frac{q^{mh+nk}a_{m,h}a_{n,k}}{1+\one_{h=k}}\,
 \mathcal R_{x,y} G_{m,h}(x)G_{n,k}(y)\big(\mathcal T(x-y)-1\big).
\end{equation}
The term $-1$ subtracts $([s]\Zcal)^2/2$ by~\eqref{eq:hook}. Indeed, either the heights are different and we order them, or they coincide and the sum over $m,n$ still counts ordered pairs. We identify the terms from the interaction factor, including the extra residues that have to be removed.

\subsection{Different heights and ordinary pairs}
Read the two strips in order of decreasing height. The first occupies a content interval $[p,v)$ with $p\le0<v$ and $v-p=m$. Since the bits of the empty shape are $\epsilon_i=\one_{i<0}$, its addition changes only the bit at $p-1$ from one to zero and the bit at $v-1$ from zero to one. The next interval $[p',v')$, with $v'-p'=n$, can therefore have precisely three forms
\begin{equation*}
 p'\le0<v',\ p'\ne p,\ v'\ne v,\qquad
 p'=v<v',\qquad p'<v'=p .
\end{equation*}
Call the first type ordinary and the other two extensions. For $h=k$ we seek only ordinary pairs. A single jump of diagonal length two gives two distinct starts on the nonpositive side and two distinct ends on the positive side. Indeed the counts increase twice and decrease twice in steps of one. Both matchings of starts to ends and both orders of addition produce the same diagram.

Before restricting to $s=0$, remove the factors of the inverse Euler weight that vanish or have a pole there. Their net contribution was computed in Lemma~\ref{lem:strip}. The remaining product can be computed from the specialized character, dropping its terms of additive weight zero. The next lemma isolates the contribution of a single interval to that product. It includes the sign from $(-q)^{|\pi|}$ but omits the insertions.

\begin{lemma}\label{lem:self}
For $I=[p,v)$ of length $m$ put $P_I=\sum_{i\in I}A^i$ and $S_h=\sum_{j=0}^{h-1}W^j$. Substitute $Q_\pi=P_I S_h$ in~\eqref{eq:V} at $B=A^{-1}$. The product of the inverse Euler factors of nonzero weights, times $(-1)^{mh}$, is
\[
 h^{\one_{0\in I}-2}
 \left(1-\frac{h^2}{m^2t^2}\right)
 \prod_{\substack{i\in I\\i\ne0}}\frac{it+h}{it}.
\]
\end{lemma}
\begin{proof}
As $(2-A-A^{-1})P_IP_I^*=2-A^m-A^{-m}$, the character is
\[
 U_I S_h-W^{-1}U_I^* S_h^*,\qquad
 U_I=P_I-2+A^m+A^{-m}.
\]
For one monomial $A^i$ of $U_I$ with $i\ne0$ the signed factor telescopes to
\[
 (-1)^h\prod_{j=0}^{h-1}\frac{-it-j-1}{it+j}=\frac{it+h}{it}.
\]
For the constant monomial omit the zero weight in the denominator. The factor becomes $(-1)^h(-1)^hh!/(h-1)!=h$. These signs multiply to $(-1)^{mh}$ since $U_I$ has rank $m$. The constant multiplicity is $\one_{0\in I}-2$ and the pair of exponents $\pm m$ gives the factor in parentheses.
\end{proof}

For residues in~\eqref{eq:pair} the endpoints and the integration variables are related by
\[
 x=(v-1)t,\quad y=(v'-1)t,\quad d=x-y.
\]
In particular the four arguments $d,d-u_1+u_2,d-u_1,d+u_2$ are $(v-v')t,(p-p')t,(p-v')t,(v-p')t$, respectively.

\begin{lemma}\label{lem:poles}
In the part of~\eqref{eq:pair} containing $\mathcal T(x-y)$, the residues for $h>k$ give exactly the contribution to $[s^2]\Zcal$ of order-two partitions with two different heights. For $h=k$ the ordinary residues give exactly the single jumps of diagonal length two. The remaining residues then occur at $y=x-u_1$ and $y=x+u_2$.
\end{lemma}
\begin{proof}
For fixed $y$ on the outer circle, the only inner poles are $x=it$ for $0\le i<m$. After this first residue, the outer circle encloses $y=jt$ for $0\le j<n$ and the two positions $y=x-u_1,x+u_2$, subject to cancellation of poles. The first of the two positions has $y/t<0$ and the second has $y/t\ge n$. All other possible poles have nonzero integral displacement from the origin as $t\to0$.

For an actual two-strip configuration the box character at $B=A^{-1}$ is
$\sum_{i=p}^{v-1}A^i S_h+\sum_{i=p'}^{v'-1}A^i S_k$.
The two separate contributions are given by Lemma~\ref{lem:self}. On expanding the quadratic term, the mixed part of~\eqref{eq:V} is $H-W^{-1}H^*$ with
\begin{equation*}
 H=(A^p-A^v)(A^{-p'}-A^{-v'})
 \bigg(\sum_{j=1}^k W^{-j}-\sum_{j=h-k}^{h-1}W^j\bigg),
\end{equation*}
since the last parenthesis is $S_h S_k^*(W^{-1}-1)$. For an endpoint monomial of positive multiplicity in the first two factors of $H$, denote its additive weight by $d$. Pairing its vertical translates with the dual terms in $-W^{-1}H^*$ gives the inverse Euler ratio
\begin{equation}\label{eq:rho}
 \prod_{j=1}^k\frac{-d+j-1}{d-j}
 \prod_{j=h-k}^{h-1}\frac{d+j}{-d-j-1}=\rho(d).
\end{equation}
The reciprocal is taken for a negative endpoint monomial. With $x=(v-1)t$, $y=(v'-1)t$ the four factors give $\mathcal T(x-y)$.

At ordinary poles both intervals contain zero. For each, Lemma~\ref{lem:self} gives $-W_1$ for the corresponding hook. The two minus signs cancel, and the insertions multiply because their exponents add. Thus the product of the two hook residues times $\mathcal T(x-y)$ gives the coefficient of $s^2$ when $h>k$, by Lemma~\ref{lem:strip}. For equal heights the four representations of the shape have the same specialized character, and hence the same product over nonzero weights. The endpoints are distinct even if the lengths agree, so the divisor two in~\eqref{eq:pair} gives the required multiplier $4/2=2$. A repeated start or end makes a numerator of $\mathcal T$ vanish, killing that residue.

For an extension with $h>k$, one of the two denominator arguments of $\mathcal T$ is zero. Denote this argument by $z$. The zero factor in~\eqref{eq:rho} is $-z$, from $j=1$ in the first product. Dropping it and inverting the remaining ratio gives
\[
 \left(\lim_{z\to0}\frac{\rho(z)}{-z}\right)^{-1}=\frac{hk}{h-k}.
\]
The first interval still gives $-W_1$. The second now misses zero, so by Lemma~\ref{lem:self} its signed product including the insertion is $-a_{n,k}G_{n,k}(y)$. After restoring $s^2$, the coefficient relative to the first hook with its insertion is
\[
 a_{n,k}G_{n,k}(y)\frac{hk}{h-k}
\]
times the other three endpoint factors. This is exactly the second residue. Indeed, at $y_0=x-u_1$ we have $v'=p$, and at $y_0=x+u_2$ we have $p'=v$. In both cases $y=y_0+\eta$ gives $z=-\eta$, hence
\[
 \frac1{\rho(-\eta)}=\frac{hk}{(h-k)\eta}+O(1).
\]
For $h=k$ the zero of $\rho$ at the origin is double. The two positions then give double poles, and neither corresponds to a geometric extension.
\end{proof}

\subsection{Equal heights}
Write $\mathcal E$ for the total contribution of these extra double poles, including their factor $1/2$. The two intervals at either pole concatenate to one hook. We will collect all ways of cutting that hook. For the common height $h$ define
\begin{equation*}
 \phi(d)=\frac2d-\frac{2d}{d^2-h^2},\qquad
 b(d)=\frac1{d+h}-\frac1d.
\end{equation*}
For a hook of length $M_0$ with arm $r_0$ and leg $l=M_0-1-r_0$ define
\begin{align}
 E_{M_0,h,r_0}
 &=\sum_{i=1}^{r_0}\phi(it)-\sum_{i=1}^l\phi(it)
 +\frac{l-r_0}{2}\phi(M_0t)\nonumber\\
 &\quad+\frac12\sum_{\substack{-l\le i\le r_0\\i\ne0}}
 |i|\big(b(it)+C'_h(it)\big).\label{eq:extra}
\end{align}

\begin{lemma}\label{lem:extra}
With $W_1,I$ of the indicated single stack,
\begin{equation*}
 \mathcal E=\sum_{M_0,h\ge1}q^{M_0h}
 \sum_{r_0=0}^{M_0-1} W_1 I(0) E_{M_0,h,r_0}.
\end{equation*}
\end{lemma}
\begin{proof}
Set $M_0=m+n$, $R=u_1+u_2$ and
$\beta=-\phi(u_1)-\phi(u_2)+\phi(R)$.
Here $\rho(d)=d^2/(d^2-h^2)$, $\phi=\rho'/\rho$ and $a_{m,h}\rho(u_1)=-1/h^2$.
At $y=x-u_1+\eta$ the interaction is
\begin{equation*}
 \frac{\rho(u_1-\eta)\rho(u_2-\eta)}{\rho(R-\eta)}
 (1-h^2/\eta^2).
\end{equation*}
After multiplication by $a_{m,h}a_{n,h}$ the principal part is
$a_{M_0,h}(\eta^{-2}+\beta\eta^{-1})$. Indeed the constant factor multiplying $\eta^{-2}$ is $-1/(h^2\rho(R))=a_{M_0,h}$, and the logarithmic derivative of the regular ratio at zero is $\beta$. At $y=x+u_2+\eta$ the evenness of $\rho$ reverses the sign of $\beta$.

At the first position the two column products concatenate to $G_{M_0,h}(x)$, and at the second to $G_{M_0,h}(x+u_2)$. For the original inner pole $x=it$, $0\le i<m$, the arm length of the concatenated hook is $r_0=i$ or $r_0=i+n$. The extra multipliers of~\eqref{eq:hook}, before division by two, are respectively
\begin{equation*}
 (\log G_{n,h})'(r_0t-u_1)+\beta,\qquad
 (\log G_{n,h})'(r_0t)-\beta .
\end{equation*}
Here $(\log G)'$ means $G'/G$. These derivatives are regular because the second interval omits the central content. We sum only over the original inner poles $0\le i<m$. Summing over every pole of the concatenated product would count additional cuts.

Fix $M_0,r_0$ and interchange $m,n$ in the second sum. The first family of cuts has $r_0<m<M_0$ and its derivative covers contents $-l,\ldots,r_0-m$. The second family has $1\le m\le r_0$ and its derivative covers $r_0-m+1,\ldots,r_0$. Each nonzero content $i$ thus occurs $|i|$ times. Since $g'_h/g_h=b+C'_h$, division by two gives the second line of~\eqref{eq:extra}.

For the constant part write $\beta_m=\phi(M_0t)-\phi(mt)-\phi((M_0-m)t)$. The two families give
\[
 \frac12\left(\sum_{m=r_0+1}^{M_0-1}\beta_m-\sum_{m=1}^{r_0}\beta_m\right)
 =\frac{l-r_0}{2}\phi(M_0t)+
 \sum_{i=1}^{r_0}\phi(it)-\sum_{i=1}^{l}\phi(it),
\]
by reflecting the index $m\mapsto M_0-m$ in the last term of $\beta_m$. This is the first line of~\eqref{eq:extra}.
\end{proof}

\section{The corrected second coefficient}\label{sec:correct}

\subsection{Differentiating one stack}
We first combine the order-two term of a single stack with the double poles of the preceding section. Write $m$ for the entire length of the hook, $r_0$ for its arm length and $l=m-1-r_0$ for its leg length. All $t$-derivatives in this subsection keep the hook, the height $h$ and the markers fixed. Put
\begin{equation*}
 R_{m,h,r_0}=\sum_{j=1}^h\left(
 \sum_{i=-l}^{r_0}\frac1{j+it}+
 (2-\one_{j=h})\left(\frac{j}{j^2-m^2t^2}-\frac1j\right)\right).
\end{equation*}

\begin{lemma}\label{lem:corr}
For a single stack of size $mh$,
\begin{align*}
 [s^2]\big((-1)^{mh} w_\pi I(s)\big)-W_1 I(0) E_{m,h,r_0}
 =-\tfrac12\partial_t(W_1 I(0))+W_1 I(0)R_{m,h,r_0}.
\end{align*}
\end{lemma}
\begin{proof}
For this calculation set
\[
 L(v)=\frac1{v-h}-\frac1v,\qquad
 S(v)=\sum_{j=1}^h\frac1{v-j},\qquad H_j=\sum_{i=1}^j\frac1i,\quad H_0=0.
\]
For $v(0)\ne0$ among the weights in~\eqref{eq:list}, differentiation of the product for $b_h$ gives
\[
 \left.\partial_s\log b_h(v(s),s)\right|_{s=0}
 =v'(0)L(v(0))-S(v(0)).
\]
Here and below the logarithmic derivative of a nonzero rational function means its derivative divided by the function. For the exceptional term $-\langle s\rangle$ take the logarithmic derivative of $b_h(s,s)^{-1}/s$ instead. This gives $-H_{h-1}$. Summing the corner, arm and leg contributions in~\eqref{eq:list} now yields
\begin{align*}
 W_2/W_1={}&-H_{h-1}-lL(mt)+(l+1)L(-mt)-S(mt)-S(-mt)\\
 &+\sum_{j=1}^{r_0}\big(-L(jt)+L(-jt)-S(-jt)\big)\\
 &+\sum_{j=1}^l\big(-L(-jt)+(1-j)L(jt)-S(jt)\big).
\end{align*}
The insertion contributes
\[
 \frac{(\partial_s I)(0)}{I(0)}=\sum_{j=1}^l jC'_h(-jt),
\]
since only the leg weights $j(s-t)$ move with $s$. Subtract $E_{m,h,r_0}$ from the sum of the two logarithmic derivatives. The $C'_h$ terms leave $-\tfrac12\sum_{i=-l}^{r_0}i C'_h(it)=-\tfrac12\partial_t\log I(0)$.

For the remaining terms use $\phi(v)=-L(v)+L(-v)$ and $b(v)=-L(-v)$. Apart from the $S$-terms, subtraction of the two sums of $\phi$ in~\eqref{eq:extra} leaves zero on the arm and $-jL(jt)=j b(-jt)$ on the leg. Subtracting the $b$-terms of that formula therefore leaves
\[
 -\frac12\sum_{\substack{-l\le i\le r_0\\i\ne0}}i b(it)
 =-\frac12\partial_t\log
 \prod_{\substack{-l\le i\le r_0\\i\ne0}}\frac{it+h}{it}.
\]
At the corners the combination is $-lL(mt)+(l+1)L(-mt)-(l-r_0)\phi(mt)/2$, or equivalently
\begin{equation*}
 \frac{m-1}{2}\phi(mt)-b(mt)
 =-\tfrac12\partial_t\log\left(\frac{h^2}{(mt)^2}-1\right)-\frac{h}{h^2-m^2t^2}.
\end{equation*}
Together the three logarithmic derivatives account for $-\tfrac12\partial_t\log(W_1 I(0))$ by~\eqref{eq:hook}. The $S$-terms and $-H_{h-1}$ give
\begin{equation*}
 \sum_{j=1}^h\left(\sum_{i=-l}^{r_0}\frac1{j+it}
                   +\frac{2j}{j^2-m^2t^2}\right)-H_h-H_{h-1}.
\end{equation*}
Here $-H_h$ compensates for the term $i=0$ inserted in the sum. Since $H_h+H_{h-1}=\sum_{j=1}^h(2-\one_{j=h})/j$, the last corner fraction changes the coefficient of $j/(j^2-m^2t^2)$ from two to one at $j=h$. This gives $R_{m,h,r_0}$. Multiplying by $W_1 I(0)$ proves the formula.
\end{proof}

\subsection{The limit at the axis}
For positive integers $h,k$ define
\begin{equation*}
 \cL_h(x)=\sum_{m\ge1} q^{hm} U(h,m;x),\qquad
 K_{h,k}(d)=\frac1{d^2}+\frac1{(d+h-k)^2}
              -\frac1{(d+h)^2}-\frac1{(d-k)^2}.
\end{equation*}
Use the nested circles of Section~\ref{sec:pairs} at $t=0$ and put
\begin{align}
 S_0&=\sum_{h>0}\Res_{x=0}\cL_h(x)\sum_{j=1}^h\frac1{x+j},\nonumber\\
 T_0&=\sum_{h\ge k>0}
 \frac{\mathcal R_{x,y}\cL_h(x)\cL_k(y)K_{h,k}(x-y)}{1+\one_{h=k}}.\label{eq:ST}
\end{align}
The nesting $r_x<r_y$ matters in $T_0$ because $K_{h,k}$ has a pole on $x=y$. With the radii fixed the two integrations may be interchanged.

\begin{lemma}\label{lem:limits}
The two corrections have limits
\begin{align*}
 \lim_{t\to0}\frac1{\delta_1}
 \sum_{m,h\ge1}q^{mh}\sum_{r_0=0}^{m-1}
 W_1 I(0) R_{m,h,r_0}&=-S_0,\\
 \lim_{t\to0}\frac{\mathcal P}{\delta_1}&=-T_0 .
\end{align*}
\end{lemma}
\begin{proof}
The second term inside the sum defining $R_{m,h,r_0}$ is independent of the arm and is $O(t^2)$. After summing over the arms and dividing by $\delta_1$, its contribution tends to zero by the regular circle integral in the proof of Proposition~\ref{prop:A}. For the first term multiply the integrand $G_{m,h}(x)$ there by
\[
 \sum_{j=1}^h\sum_{i=0}^{m-1}\frac1{j+x-it}.
\]
This introduces no poles inside the circle and gives the desired values at $x=r_0t$. The multiplier tends uniformly to $m\sum_{j=1}^h(x+j)^{-1}$. Since $a_{m,h}/\delta_1\to-1/m^2$ and $G_{m,h}\to mU(h,m;x)$, this proves the first limit.

For the second limit take $d=x-y$ on the nested circles. All four arguments of $\rho$ stay away from its zeros and poles. In the logarithm of the ratio $\mathcal T(d)$ the constant and linear terms cancel. The coefficient of $(\log\rho)''(d)$ is $((u_2-u_1)^2-u_1^2-u_2^2)/2=-mnt^2$. Thus, uniformly on the circles,
\[
 \mathcal T(d)-1=-mnt^2(\log\rho)''(d)+O(t^3)
 =mnt^2 K_{h,k}(d)+O(t^3).
\]
The last equality follows by differentiating the four linear factors of $\rho$. Since
\[
 mnt^2a_{m,h}a_{n,k}/\delta_1\longrightarrow-1/(mn),
\]
the remainder in~\eqref{eq:pair} contributes $O(t)$ after division by $\delta_1$. The limits of the column products are $mU(h,m;x)$ and $nU(k,n;y)$, which gives the second limit.
\end{proof}

\begin{proposition}\label{prop:B}
The second scalar is given by
\begin{equation}\label{eq:B}
 \widehat B_\kk=-(D+1)\widehat A_\kk-\lab(S_0+T_0).
\end{equation}
\end{proposition}
\begin{proof}
Put $Z_j=[s^j]\Zcal$ and $P_0(t)=P_\kk(t,-t,1)$. As $Z_0=1$,
\[
 [s^2]\log\Zcal=Z_2-\tfrac12 Z_1^2
 =\sum_{m,h\ge1}q^{mh}\sum_{r_0=0}^{m-1}
 [s^2]\big((-1)^{mh}w_\pi I(s)\big)+\mathcal P-\mathcal E ,
\]
where $\pi$ in the sum is the corresponding single stack. Indeed, Lemmas~\ref{lem:strip} and~\ref{lem:poles} account for the other partitions, and Lemma~\ref{lem:extra} removes the extra poles. Since $\lab Z_1=\delta_1P_0$, comparison of the second coefficients in $\lab\log\Zcal=\delta P_\kk(t,s-t,1)$ gives
\[
 [s]P_\kk(t,s-t,1)
 =\frac{\lab[s^2]\log\Zcal-\delta_2P_0}{\delta_1}.
\]
Apply Lemma~\ref{lem:corr} to the single stacks together with $-\mathcal E$. The derivative and the correction for division by $\delta$ give
\begin{equation*}
 \frac{-\tfrac12\partial_t(\delta_1 P_0)-\delta_2 P_0}{\delta_1}
 =-\tfrac12 P_0'(t)-\frac{P_0(t)}{1-t^2},
\end{equation*}
whose limit is $-\widehat A_\kk$ since $P_0$ is even and regular. The remaining terms tend to $-\lab(S_0+T_0)$ by Lemma~\ref{lem:limits}. Subtracting $D\widehat A_\kk$ as in~\eqref{eq:axis} proves~\eqref{eq:B}.
\end{proof}

\section{Elimination of the ordering}\label{sec:arith}

The height restriction $h\ge k$ in~\eqref{eq:ST} prevents the immediate factorization of the double sum. We first combine a strip of height $j$ and a translated strip of height $k$ into one of height $j+k$. We then use conjugation of partitions with two distinct part sizes to remove the remaining inequality.

For a Laurent series at infinity with finitely many positive powers of $x$, let $\PT$ project onto the strictly negative powers and $\RT$ onto the polynomial part. Both projections commute with translation in $x$, since expanding $(x+b)^{-a}$ for $a>0$ gives only negative powers. Only $x^{-1}$ contributes to $[x^{-1}]$ after translation, so $\Tr$ is translation invariant. Write $P_h^-=\PT\cL_h$ and $R_h^+=\RT\cL_h$. A prime on a function denotes its derivative in the displayed argument. Each coefficient of $\cL_h$ is a Laurent polynomial. Its translates can have poles away from zero, so we retain the local residue $\Res_0=\Res_{x=0}$ until these poles have been eliminated.

\subsection{Joining adjacent intervals}

\begin{lemma}\label{lem:split}
The nested integral in~\eqref{eq:ST} satisfies
\begin{align}
 T_0={}&\sum_{H\ge k>0}\Res_0\cL_H(x)(R_k^+)'(x)\nonumber\\
 &+\sum_{j,k>0}\Res_0(\cL_j(x)-\cL_{j+k}(x))(P_k^-)'(x+j).\label{eq:split}
\end{align}
\end{lemma}
\begin{proof}
For fixed $x$ on the inner circle we can perform the $y$-integration first, since the integrand is continuous on the product of the circles. For any integer $b$,
\[
 \frac1{2\pi\mathrm i}\oint_{|y|=r_y}
 \frac{\cL_k(y)}{(x-y+b)^2}\,dy
 =\begin{cases}
 (R_k^+)'(x),& b=0,\\
 -(P_k^-)'(x+b),& b\ne0 .
 \end{cases}
\]
Indeed, when $b=0$ expand in $x/y$ to obtain $\sum_{a\ge1}a x^{a-1}y^{-a-1}$ for the kernel. Otherwise expand in $y/(x+b)$ to obtain $\sum_{a\ge1}a y^{a-1}(x+b)^{-a-1}$.

The first kernel of $K_{h,k}$ gives the first sum of~\eqref{eq:split}, with the diagonal completed by the second kernel when $h=k$. For $h>k$ the second kernel gives the term with $-\cL_{j+k}$ upon setting $j=h-k$. The two negative kernels have shifts $h$ and $-k$. Neither has a pole in the closed bidisc. Interchanging $x,y$ and $h,k$ in the latter therefore gives the former with the opposite ordering of heights. On the diagonal they occur with a factor $1/2$ each. Together they give the term with $+\cL_j$ over all ordered pairs.
\end{proof}

For $h>0$ set $Y_h(x)=q^h g_h(x)$ and $\chi_h=V'_h-V'_0$. Thus $\cL_h=\sum_{p\ge1}Y_h^p/p$ and $Y_h'=Y_h\chi_h$.

\begin{lemma}\label{lem:triangle}
For $j,k>0$ and $H=j+k$,
\[
 \Res_0\big((\cL_j(x)-\cL_H(x))\cL'_k(x+j)\big)
 =\Res_0\big(\cL_j(x)\cL'_H(x)-\cL_H(x)\chi_j\big).
\]
\end{lemma}
\begin{proof}
The difference equation for $F$ gives $Y_j(x)Y_k(x+j)=Y_H(x)$. We claim that
\begin{equation}\label{eq:triangle}
 (\cL_j(x)-\cL_H(x))\cL'_k(x+j)
 =\sum_{p\ge b\ge1}\frac{Y_j(x)^{p-b}Y_H(x)^b}{p}(V'_H-V'_j).
\end{equation}
In the product with $\cL_j$, the term of indices $p,b\ge1$ is
\[
 \frac{Y_j(x)^pY_k(x+j)^b}{p}(V'_H-V'_j).
\]
For $b>p$ its powers equal $Y_H(x)^pY_k(x+j)^{b-p}$, so these terms cancel the entire product with $\cL_H$. This proves~\eqref{eq:triangle} without dividing by a series of positive $q$-order.

For $p>b$ put $a=p-b$. The derivative of $Y_j^aY_H^b$ has zero residue, giving
\[
 \Res_0\big(Y_j^aY_H^b(a\chi_j+b\chi_H)\big)=0.
\]
Hence the residue of $Y_j^aY_H^b(\chi_H-\chi_j)/(a+b)$ is that of $Y_j^aY_H^b\chi_H/a$. Summation over $a,b>0$ yields $\Res_0\cL_j\cL_H'$. For $p=b$ the term with $\chi_H$ is a constant multiple of $(Y_H^b)'$ and has zero residue. The remaining terms give $-\Res_0\cL_H\chi_j$.
\end{proof}

Put $F'_j=F'(x+j)$ and $v_+=\max(v,0)$ for real $v$. Define
\begin{equation}\label{eq:single}
 S_1=\sum_{H>0}\Tr\cL_H(x)\left(H V'_0-\sum_{j=1}^H F'_j\right).
\end{equation}

\begin{lemma}\label{lem:join}
We have
\begin{equation}\label{eq:joined}
 S_0+T_0=S_1+\sum_{d,e>0}\Tr\cL_d(x)
 \left((R_e^+)'(x+(d-e)_+)-(R_e^+)'(x+d)\right).
\end{equation}
\end{lemma}
\begin{proof}
In~\eqref{eq:split} replace $(P_k^-)'$ by $\cL_k'-(R_k^+)'$. For the terms with $\cL_k'$ apply Lemma~\ref{lem:triangle}. For $j<H$ we have
\[
 \Res_0\cL_j\cL'_H
 =\Res_0\big(\cL_j(R_H^+)'-\cL_H(R_j^+)'\big).
\]
Indeed, two polynomial parts or two negative parts with one derivative have zero residue. Integration by parts gives the minus sign. The negative term cancels the strict part of the first sum of~\eqref{eq:split}, and the positive term reverses the inequality. Together with the diagonal this gives
\[
 \sum_{d\le e}\Res_0\cL_d(x)(R_e^+)'(x)
\]
over positive $d,e$. The translated polynomial parts of the second sum of~\eqref{eq:split} give
\[
 -\sum_{j,k>0}\Res_0\cL_j(x)(R_k^+)'(x+j)
 +\sum_{H>k>0}\Res_0\cL_H(x)(R_k^+)'(x+H-k).
\]
The last sum supplies the missing range $d>e$ with shift $d-e$. All three integrands are Laurent polynomials, so we may now replace $\Res_0$ by $\Tr$ to obtain the double sum of~\eqref{eq:joined}.

For each $H$, the remaining terms from Lemma~\ref{lem:triangle} combine with $S_0$ to give the following multiplier of $\cL_H$ under $\Res_0$
\begin{equation*}
 \sum_{j=1}^H\frac1{x+j}-\sum_{j=1}^{H-1}(V'_j-V'_0)
 = H V'_0-\sum_{j=1}^H F'_j+(V'_H-V'_0).
\end{equation*}
The last difference has zero residue against $\cL_H$, since $Y_H^b\chi_H=(Y_H^b)'/b$. The other terms have no poles away from zero, so their residue is the trace in~\eqref{eq:single}.
\end{proof}

\subsection{A polynomial residue}
To separate the two positive levels, allow $d,e,n,m$ to be formal variables. Interpret~\eqref{eq:U} as the Laurent expansion
\[
 U(d,n;x)=\frac1n\exp\!\left(n\big(\log(1+d/x)+F(x+d)-F(x)\big)\right)
\]
at infinity with coefficients in the algebra of square-zero markers. For each marker monomial the positive powers of $x$ are bounded, since the exponential involving $F$ terminates. Define
\begin{align}
 D_0(d,e,n,m)&=\Tr\big[(\PT U(d,n;x))\,\partial_x(\RT U(e,m;x))\big],\nonumber\\
 J(d,e,n,m)&=\Tr\big[U(d,n;x)\,\partial_x U(e,m;x)\big].\label{eq:J}
\end{align}
The only term with a negative power of $n$ in $U(d,n;x)$ is the constant $1/n$. Either $\PT$ or $\partial_x$ kills it. Computing $D_0$ requires only finitely many negative powers of $x$ in the first factor, each with polynomial coefficients after projection. Thus $D_0$ is polynomial in $d,e,n,m$.

For a substitution $\alpha$ on these four variables write $P^\alpha=P\circ\alpha$ and $P^{\alpha\beta}=(P^\alpha)^\beta$. The symbols $s,t$ in this section denote substitutions only. Set
\begin{align*}
 s(d,e,n,m)&=(e,d,m,n),&
 \iota(d,e,n,m)&=(n+m,n,e,d-e),\\
 t(d,e,n,m)&=(d,d-e,n+m,-m).
\end{align*}
Integration by parts gives $J=D_0-D_0^s$, since a product of two polynomial parts or of two negative parts with one derivative has zero residue. In particular $J$ extends polynomially to zero multiplicities.

Let $\bar1,\bar2$ negate the pairs $(d,n),(e,m)$ respectively, and let $-$ negate both pairs. Denote the even and odd parts of a polynomial under $-$ by subscripts $E,O$. The subscript $ee$ means the even part separately in the two pairs, obtained by averaging over both sign changes.

\begin{lemma}\label{lem:base}
The odd part $J_O$ satisfies $J_O^t=J_O$.
\end{lemma}
\begin{proof}
In fact $J^{-t}=-J$. Extend the notation $\chi_i=V'_i-V'_0$ to formal shifts $i$ and put
$Y=\exp(n(V(x+d)-V(x))+m(V(x+e)-V(x)))$.
Then $J=\Tr Y \chi_e/n$. Apply the composition $-t$, which gives $(-d,e-d,-n-m,m)$, and translate the new base point to $x+d$. The exponential becomes $Y$ again and the remaining multiplier becomes
$-(\chi_e-\chi_d)/(n+m)$. Since $\Tr Y'=\Tr Y(n\chi_d+m\chi_e)=0$, we obtain
\[
 J^{-t}=-\frac1{n+m}\Tr Y(\chi_e-\chi_d)
       =-\frac1n\Tr Y\chi_e=-J .
\]
The calculation over $\Q(d,e,n,m)$ with the markers adjoined proves a polynomial identity. Simultaneous negation commutes with $t$, so taking odd parts gives $-J_O^t=-J_O$.
\end{proof}

\subsection{Conjugation and the diagonal}

For a polynomial $P$ in the four variables write
\[
 \Sigma P=\sum_{d,e,n,m\ge1} q^{dn+em}P(d,e,n,m).
\]
The subscripts $>$ and $=$ restrict this sum to $d>e$ and $d=e$, respectively. To avoid ambiguity, a superscript on a projected polynomial acts after the indicated projection.

\begin{lemma}\label{lem:exchange}
The double sum in~\eqref{eq:joined} equals
\begin{equation}\label{eq:exchange}
 2\Sigma (D_0)_{ee}+\tfrac12\Sigma_= J_O^\iota .
\end{equation}
\end{lemma}
\begin{proof}
The identity $U(-d,-n;x)=-U(d,n;x-d)$ follows from the expansion at infinity. Put $R_{e,m}(x)=\RT U(e,m;x)$. Since $\partial_x R_{e,m}$ is polynomial, in $D_0$ one may use the full $U(d,n;x)$ in place of its negative part. Translation in the trace now gives
\begin{align*}
 D_0^{\bar1}&=-\Tr U(d,n;x) R_{e,m}'(x+d),\\
 D_0^-&=\Tr U(d,n;x) R_{e,m}'(x+d-e).
\end{align*}
In particular $D_0^-=D_0$ on $d=e$. Expand both $\cL$-series in the double sum of~\eqref{eq:joined}. Interchange the two pairs of variables on $d<e$. We obtain
\begin{align*}
 \Sigma_>(D_0^s+D_0^-)+\Sigma_=D_0+\Sigma D_0^{\bar1}
 &=\Sigma\big((D_0)_E+D_0^{\bar1}\big)-\Sigma_>J_O .
\end{align*}
For the equality, group the first unrestricted even part into pairs related by $s$. Off the diagonal,
\[
 (D_0)_E+(D_0^s)_E-J_O=D_0^-+D_0^s
\]
by $J=D_0-D_0^s$. On the diagonal $(D_0)_E=D_0$.
On $d>e$ the partition with $n$ parts of size $d$ and $m$ parts of size $e$ has conjugate with $e$ parts of size $n+m$ and $d-e$ parts of size $n$. This is the involution $\iota$, which preserves the domain and $dn+em$. Moreover $\iota s\iota=t$ as substitutions, so Lemma~\ref{lem:base} gives $(J_O^\iota)^s=J_O^{t\iota}=J_O^\iota$. Conjugating in the restricted sum and then using symmetry gives
\begin{equation*}
 \Sigma_>J_O=\tfrac12\left(\Sigma J_O^\iota-\Sigma_=J_O^\iota\right).
\end{equation*}
For the unrestricted term, $st$ applied to $(n,-m,d,-e)$ gives $\iota(d,e,n,m)$. Since $J_O^s=-J_O$ and $J_O^t=J_O$,
\begin{equation*}
 J_O^\iota(d,e,n,m)=J_O^{st}(n,-m,d,-e)=-J_O(n,-m,d,-e).
\end{equation*}
Interchanging levels and multiplicities in the unrestricted sum and then using simultaneous oddness gives
$\Sigma J_O^\iota=-\Sigma J_O^{\bar2}=\Sigma J_O^{\bar1}$.
Write $B=(D_0)_O$ temporarily. Then $J_O=B-B^s$ and
\[
 \Sigma (B^s)^{\bar1}=\Sigma B^{\bar2}=-\Sigma B^{\bar1}.
\]
Thus $\Sigma J_O^\iota=2\Sigma B^{\bar1}$. This cancels the odd part of $\Sigma D_0^{\bar1}$ in the expression above. What remains in the unrestricted sum is $(D_0)_E+((D_0)_E)^{\bar1}=2(D_0)_{ee}$, proving~\eqref{eq:exchange}.
\end{proof}

\begin{proposition}\label{prop:final}
For positive integers $H,N$ define
\begin{equation}\label{eq:W}
 W_0(H,N)=\frac12\Tr U(H,N;x)
 \left(H V'_0+\sum_{j=1}^H\left(\frac1{x+j}-F'_j\right)\right).
\end{equation}
Then
\begin{equation}\label{eq:final}
 S_0+T_0=\sum_{H,N\ge1}q^{HN} W_0(H,N)+2\Sigma (D_0)_{ee}.
\end{equation}
Here the extraction in~\eqref{eq:W} is at infinity, including for the shifted reciprocals.
\end{proposition}
\begin{proof}
On $d=e$ the substitution $\iota$ gives $(n+m,n,d,0)$. Put $H=n+m$, $j=n$ and $N=d$. Although $U(j,m;x)$ has a pole at $m=0$, its $x$-derivative is regular there, with value $V'_j-V'_0$. Hence by polynomial continuation
\begin{equation*}
 J(H,j,N,0)=\Tr U(H,N;x)(V'_j-V'_0).
\end{equation*}
Translating $x$ to $x+H$ gives
\[
 J(-H,-j,-N,0)=-\Tr U(H,N;x)(V'_{H-j}-V'_H)
              =-J(H,H-j,N,0).
\]
Indeed $U(H,N;x)(V'_H-V'_0)=\partial_x U(H,N;x)/N$ has zero trace. Thus summing the odd part over $1\le j<H$ gives the sum of $J$ itself. We may add $j=H$ by the same derivative identity. It follows that
\[
 \Sigma_=J_O^\iota
  =\sum_{H,N\ge1}q^{HN}\Tr U(H,N;x)\sum_{j=1}^H(V'_j-V'_0).
\]
Adding half of this expression to $S_1$ replaces its multiplier by
\[
 H V'_0-\sum_{j=1}^H F'_j+\frac12\sum_{j=1}^H(V'_j-V'_0)
 =\frac12\left(HV'_0+\sum_{j=1}^H\left(\frac1{x+j}-F'_j\right)\right).
\]
This is the multiplier in~\eqref{eq:W}. Lemmas~\ref{lem:join} and~\ref{lem:exchange} now give~\eqref{eq:final}.
\end{proof}

\section{Weight bounds and examples}\label{sec:bounds}

\subsection{Odd Lambert series}
For odd integers $s\ge3$ put $L_s=\sum_{h,m\ge1}h^{s-1}q^{hm}$. These series are convenient for counting weights. For an integer $v\ge1$ the identity
\begin{equation*}
 [x^n]\frac{x^v(1+x)}{(1-x)^{2v+1}}
 =\frac{2n^2}{(2v)!}\prod_{j=1}^{v-1}(n^2-j^2)\qquad(n\ge1)
\end{equation*}
follows by adding $\binom{n+v}{2v}$ and $\binom{n+v-1}{2v}$. Summing over levels and interchanging the two indices in $L_s$ gives a triangular relation. In fact, $Z(2v+1)$ is $2L_{2v+1}/(2v)!$ plus a linear combination of the $L_{2j+1}$ for $1\le j<v$. This change preserves the filtration in both directions, also after applying $\D$. For nonnegative integers $a,b$ with $a-b$ positive and even,
\begin{equation}\label{eq:mon}
 \sum_{h,m\ge1} h^a m^b q^{hm}=\D^b L_{a-b+1}\in\mathcal V_{a+1}^{[1]} .
\end{equation}

We now bound the exponents of the levels and multiplicities. For $H,N$ formal, expand the single factor as
\begin{equation}\label{eq:degree}
 U(H,N;x)=\sum_{p\ge0}\frac{N^{p-1}}{p!}
 \big(\log(1+H/x)+F(x+H)-F(x)\big)^p .
\end{equation}
Each of the $p$ factors in parentheses is divisible by $H$. Assign degree one to $x,H$ and zero to $N$. The logarithm has degree zero, and a monomial of degree $v$ in $F$ contributes degree $v$. In a product each marker can be used at most once, so the coefficient of $\theta_1\cdots\theta_r$ has degree at most $\sum_i(k_i+1)=D+r$ before taking a residue.

\begin{lemma}\label{lem:count}
After extraction of $\theta_1\cdots\theta_r$, the traces $(\Tr U(H,N;x))/N$ and $W_0(H,N)$ are polynomials in $H,N$. Every monomial $H^aN^b$ in them satisfies
\[
 0\le b\le a-2,\qquad a-b\in 2\mathbb Z,\qquad a\le D+r+1 .
\]
\end{lemma}
\begin{proof}

For the trace in~\eqref{eq:A}, the term $p=0$ is independent of $x$ and at $p=1$ the nonempty label gives a polynomial in $x$, with zero residue. Thus $b=p-2\ge0$ and $a\ge p$. Taking $\Tr$ adds one to the possible degree in $H$. Negating $H,N$ preserves the trace after division by $N$, by translation, so $a-b$ is even.

For~\eqref{eq:W}, expand each reciprocal $(x+j)^{-1}$ at infinity. Its coefficient of $x^{-i-1}$ for $i\ge0$ is $(-j)^i$. Summing this coefficient from $j=1$ to $H$ gives a polynomial in $H$ of degree at most $i+1$ with zero constant term. Hence the reciprocal sum is divisible by $H$ and has total degree at most zero in $x,H$. For a monomial of degree $v$ in $F$, differentiation lowers the degree by one and summation restores at most one. The whole multiplier of $U$ in~\eqref{eq:W} is therefore divisible by $H$, and each marker in it uses at most its assigned degree $k_i+1$. Only finitely many terms of the reciprocal expansion can contribute, by the bound on positive powers of $x$ in $U$.

At $p=0$ the multiplier can supply a nonempty marker monomial only through its polynomial part in $x$, whose trace vanishes. Thus $b=p-1\ge0$, $a\ge p+1$ and $a\le D+r+1$.
For parity we continue the finite sums polynomially, coefficient by coefficient at infinity. For $g(x)=1/x-F'(x)$ and $H>0$, the difference equation for the sum gives
\[
 \sum_{j=1}^{-H}g(x+j)=-\sum_{j=1-H}^0g(x+j).
\]
In $W_0(-H,-N)$ translate $x$ to $x+H$. The sign from $U$ cancels the signs of the two parts of the multiplier, and hence
\[
 W_0(-H,-N)-W_0(H,N)
 =\frac H2\Tr U(H,N;x)(V'_H-V'_0)=0 .
\]
The last equality is the trace of a derivative. This proves the required parity.
\end{proof}

\begin{lemma}\label{lem:productcount}
Every monomial $d^a n^b e^c m^l$ in $\lab(D_0)_{ee}$ satisfies
\[
 a-b,\ c-l\in 2\mathbb Z_{>0},\qquad a+c\le D+r.
\]
\end{lemma}
\begin{proof}
Apply~\eqref{eq:degree} separately to the two factors in~\eqref{eq:J}. Both $\PT$ and $\partial_x\RT$ kill the term $p=0$. In each remaining term the level exponent is at least $p$ and the multiplicity exponent is $p-1$. Separate even projection makes both differences even. Since the markers in the factors are disjoint, the total degree in $x,d,e$ is at most $D+r$ before differentiation. Taking $\partial_x$ lowers this bound by one and extracting $x^{-1}$ restores one, proving $a+c\le D+r$.
\end{proof}

\subsection{Total index two and the proof of the theorem}
The weight estimates alone allow a product when $D=2$ and $r\ge2$. To exclude this possibility, we evaluate the second scalar directly on a different specialization of the vertex.

\begin{lemma}\label{lem:two}
For a list of total index two with $z$ zero indices, $B_\kk=\D^z Z(5)$ if the positive list is $(2)$ and $B_\kk=\D^{z+1}Z(5)$ if it is $(1,1)$.
\end{lemma}
\begin{proof}
A rank insertion differentiates the connected vertex by $\D$. Since $\delta$ is independent of $q$, this also differentiates the coefficients in~\eqref{eq:AB}. It suffices to treat the two lists without zeros.

Keep the third function weight $c$ free and put $(a,b)=(t,s-t)$. For $D=2$ we have $P_\kk=\widehat A_\kk\sigma_1^2+\widehat B_\kk\sigma_2$, hence
\[
 P_\kk(t,-t,0)=-t^2\widehat B_\kk .
\]
We may first extract the coefficient of $s$ in the vertex at generic $c$, divide by $[s]\delta$ and then let $c\to0$, by Lemma~\ref{lem:poly}. Only the single stacks contribute. The inverse Euler weight has degree zero, so its signed first coefficient is $1/c$ times $W_1$ in~\eqref{eq:hook} evaluated at $t/c$. Since $[s]\delta=1/c-c/t^2$, its ratio to this coefficient of $\delta$ is
\[
 \frac{h^2c^2/(mt)^2-1}{h(1-c^2/t^2)}
 \prod_{\substack{-l\le i\le r_0\\ i\ne0}}\frac{it+hc}{it}
 \ \longrightarrow\ -\frac1h.
\]
At $c=0$ each horizontal weight $it$ occurs $h$ times. The required sums over the arm length are
\begin{equation*}
 \sum_{r_0=0}^{m-1}\sum_{i=r_0-m+1}^{r_0}i^2=\frac{m^4-m^2}{6},\qquad
 \sum_{r_0=0}^{m-1}\left(\sum_{i=r_0-m+1}^{r_0}i\right)^2
 =\frac{m^3(m^2-1)}{12}.
\end{equation*}
For the first sum each content $i$ with $|i|<m$ occurs $m-|i|$ times, so the sum is $2\sum_{i=1}^{m-1}(m-i)i^2$. For the second the inner sum equals $m(r_0-(m-1)/2)$. The displayed values follow from the sums of the first three powers.

The two insertion factors are $ht^2/2$ times the sum of the squared contents and $h^2t^2$ times the square of their sum, respectively. Multiplying by $-1/h$ and dividing by $-t^2$ gives, since $D$ is even,
\begin{align*}
 B_{(2)}&=\sum_{m,h\ge1}q^{mh}(m^4-m^2)/12=(L_5-L_3)/12=Z(5),\\
 B_{(1,1)}&=\sum_{m,h\ge1}q^{mh}mh(m^4-m^2)/12=\D Z(5).
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Proposition~\ref{prop:all} gives the intersection formula, and~\eqref{eq:AB} gives $B_\kk=0$ for $D<2$. For $A_\kk$ apply Lemma~\ref{lem:count} and~\eqref{eq:mon} to~\eqref{eq:A}. Each monomial gives a single factor of weight at most $D+r+2$. For $B_\kk$ use Propositions~\ref{prop:B} and~\ref{prop:final}. The same argument handles the trace $W_0$. In the unrestricted sum the two pairs of variables separate, so a monomial from Lemma~\ref{lem:productcount} gives
\[
 (\D^b L_{a-b+1})(\D^l L_{c-l+1})
 \quad\text{of weight}\quad (a+1)+(c+1)\le D+r+2 .
\]
The signs in~\eqref{eq:AB} do not affect these estimates. Lemma~\ref{lem:two} gives the stronger assertion for $D=2$.
\end{proof}

\subsection{The first examples}

For the rank insertion $f(x)=\theta_1$, so $C_H(x)=H\theta_1$ and~\eqref{eq:A} gives $A_{(0)}=-L_3$. On the other hand, the connected rank series is $\D\log\Zcal_X(0)$. As $\D\log\prod_{m\ge1}(1-q^m)^{-m}=L_3$, formula~\eqref{eq:local} and $\Zcal_X(0)|_{q=0}=1$ recover
\begin{equation*}
 \Zcal_X(0)=\left(\prod_{m\ge1}(1-q^m)^{-m}\right)^{K(\mu-K)}.
\end{equation*}
For $M=K_S$ this equals one, and a single divisor insertion gives $u^{-1} C_{X,(L)}^{(1)}=Kc_1(L) Z(3)$.

For trivial insertion lines and $M=K_S$, Lemma~\ref{lem:two} gives~\eqref{eq:two}. We next derive~\eqref{eq:three}, the first example in which the double sum contributes.

For the list $(3)$ write $\theta=\theta_1$. Then $F(x)=\theta F_3(x)$ with $F_3(x)=x^2(x-1)^2/24$. Put $C=F_3(x+H)-F_3(x)$ and $v_i=\binom Ni H^i$ for $i\ge0$. Thus $[\theta]U(H,N;x)=(1+H/x)^N C$. The summand of $\widehat A_{(3)}$ multiplying $q^{HN}$ in~\eqref{eq:A} is
\[
 a(H,N)=-\frac1N\sum_{i=1}^4 v_i[x^{i-1}]C .
\]
In~\eqref{eq:W} the marker can occur either in $U$ or in the multiplier. Expanding the reciprocals at infinity and using $\deg_x C=3$ gives
\begin{align*}
 2[\theta]W_0={}&\sum_{i=0}^3 v_i
 \left(H[x^i]C+\sum_{j=1}^H\sum_{p=0}^{3-i}(-j)^p[x^{i+p}]C\right)\\
 &+\sum_{i=1}^4\frac{v_i}{N}[x^{i-1}]
 \left(H F_3'(x)-\sum_{j=1}^H F_3'(x+j)\right).
\end{align*}
Substitution of $F_3$ and the identities $\sum_{j=1}^H j=H(H+1)/2$, $\sum_{j=1}^H j^2=H(H+1)(2H+1)/6$ and $\sum_{j=1}^H j^3=H^2(H+1)^2/4$ yields
\begin{equation*}
 -4a(H,N)-[\theta]W_0
 =\frac5{144}(H^5-H^3)N-\frac{H^4-H^2}{24}.
\end{equation*}
For the product term the bound $a+c\le4$ in Lemma~\ref{lem:productcount} forces the monomial $d^2e^2$, independent of $n,m$. The label must be in the second factor because the unlabelled polynomial part is constant. At multiplicity degree zero in~\eqref{eq:degree} the first factor has coefficient $[d^2]\log(1+d/x)=-1/(2x^2)$, and the second has coefficient $[e^2]\partial_x(F_3(x+e)-F_3(x))=x/2-1/4$. Their residue gives $[\theta](D_0)_{ee}=-d^2e^2/4$. By~\eqref{eq:B} and~\eqref{eq:final} this gives
\[
 \widehat B_{(3)}
 =\frac5{144}\D(L_5-L_3)-\frac{L_5-L_3}{24}+\frac12L_3^2 .
\]
Now $L_3=Z(3)$, $L_5-L_3=12Z(5)$ and $B_{(3)}=-\widehat B_{(3)}$ by~\eqref{eq:AB}. Substitution into~\eqref{eq:local} gives~\eqref{eq:three}.

For $S=\PP^2$ and $M=K_S$ the first series in~\eqref{eq:two} is $9 Z(5)$. In particular the surface bound $k+2=4$ cannot be transferred unchanged. For $q=e^{-t}$ as $t\downarrow0$, the $h=1$ summand of $Z(5)$ alone grows as $2t^{-5}$. To see the obstruction, take the numerators of~\cite[\S1.2]{O}, namely $p_s(y)=y^{s/2}$ for even $s$ and $p_s(y)=y^{(s-1)/2}(1+y)$ for odd $s$. For $s\ge2$ the function $x^s p_s(e^{-x})/(1-e^{-x})^s$ is bounded on $x>0$. Hence the factor with index $s$ at level $h$ is $O((ht)^{-s})$ uniformly in $h$. Dropping the strict ordering of the levels bounds a multiple value of indices $s_1,\ldots,s_l$ by a constant times $t^{-\sum_i s_i}\prod_i\sum_{h\ge1}h^{-s_i}$. In surface weight at most four, every finite linear combination is therefore $O(t^{-4})$.

\subsection{Varying the lines}

\begin{corollary}
For every integer $b\ge3$ the series $\D^j A_{(2v)}$ with $v,j\ge0$ and $2v+3+j\le b$ form a basis of $\mathcal V_b^{[1]}$. On any fixed surface with a line $L$ satisfying $Kc_1(L)\ne0$, these series can be recovered by varying a single tautological line in~\eqref{eq:local}.
\end{corollary}
\begin{proof}
For one label of index $k$ let $F_k$ be the polynomial with $F_k(0)=0$ and $F_k(x+1)-F_k(x)=x^k/k!$. Its leading term is $x^{k+1}/(k+1)!$. The summand in~\eqref{eq:A} multiplying $q^{HN}$ is
\[
 -\frac1N\Tr (1+H/x)^N(F_k(x+H)-F_k(x)).
\]
For $k=2v$ the sign in~\eqref{eq:AB} is positive. The coefficient of $H^{k+2}N^0$ uses only the leading term of $F_k$ and the term linear in $N$ of $(1+H/x)^N$, namely $\log(1+H/x)$. Thus it equals
\begin{equation*}
 -\frac1{(k+1)!}\sum_{i=1}^{k+1}\binom{k+1}{i-1}\frac{(-1)^{i-1}}{i}
 =-\frac2{(k+2)!},
\end{equation*}
by integrating $(1-x)^{k+1}-(-x)^{k+1}$ from zero to one. All other monomials $H^aN^b$ have $a-b<k+2$ by Lemma~\ref{lem:count}. Thus for rational coefficients $c_{s,j}$,
\[
 A_{(k)}=-\frac{2}{(k+2)!}L_{k+3}
 +\sum_{\substack{3\le s<k+3,\ s\ {\rm odd}\\ j\ge0,\ s+j\le k+3}}
 c_{s,j}\D^j L_s .
\]
After applying derivatives, induction on the odd index gives spanning within the stated weight bound.

In a finite relation among $\D^j L_s$, compare coefficients of $q^{PP'}$ at distinct primes $P,P'$. Each such coefficient equals
$(P^j+P^{j+s-1})((P')^j+(P')^{j+s-1})$.
Fixing $P$ and varying $P'$ gives infinitely many roots in the second variable. Varying $P$ then shows that the relation is a polynomial identity. The monomial $P^j(P')^{j+s-1}$ identifies its summand uniquely since $j<j+s-1$. This proves independence for the Lambert series and their derivatives. At each weight cutoff the triangular change to the indicated derivatives of $A_{(2v)}$ is square with nonzero diagonal, so those series are independent as well.

Finally take the difference between $L$ and $\cO_S$ at index $2v+1$, with $j$ additional rank insertions. After division by $u^{2v+1}$ the result is $-Kc_1(L)\D^j A_{(2v)}$.
\end{proof}

For a single insertion of index three, varying either line bundle changes only the single-factor terms in~\eqref{eq:local}. We can therefore decide exactly when two factors are necessary within the weight bound of Theorem~\ref{thm:local}.

\begin{corollary}\label{cor:depth}
We have $Z(3)^2\notin\mathcal V_6^{[1]}$. For any line bundles $M,L$ on $S$ and $X=\Tot_S(M)$ with the fiber action,
\[
 u^{-3}C_{X,(L)}^{(3)}\in\mathcal V_6^{[1]}
 \quad\Longleftrightarrow\quad K^2=0 .
\]
\end{corollary}
\begin{proof}
Since $Z(3)=L_3$ and $12Z(5)=L_5-L_3$, the space $\mathcal V_6^{[1]}$ is spanned by the first six series in the list
\[
 L_3,\quad \D L_3,\quad \D^2 L_3,\quad \D^3 L_3,\quad
 L_5,\quad \D L_5,\quad L_3^2 .
\]
Take these series as columns and extract the coefficients of $q^n$ for $1\le n\le7$ in increasing order. Using $[q^n]\D^jL_s=n^j\sum_{d\mid n}d^{s-1}$ and convolution for the last column gives
\[
 \begin{vmatrix}
 1&1&1&1&1&1&0\\
 5&10&20&40&17&34&1\\
 10&30&90&270&82&246&10\\
 21&84&336&1344&273&1092&45\\
 26&130&650&3250&626&3130&142\\
 50&300&1800&10800&1394&8364&362\\
 50&350&2450&17150&2402&16814&780
 \end{vmatrix}
 =-4\,411\,791\,360 .
\]
Any rational linear relation among the series would give the same relation among these columns. Thus $L_3^2$ lies outside the span of the first six series.

By~\eqref{eq:local}, the terms involving $A_{(3)}$ and $A_{(2)}$ lie in $\mathcal V_6^{[1]}$. The computation of $B_{(3)}$ leading to~\eqref{eq:three} gives
\[
 u^{-3}C_{X,(L)}^{(3)}
 \equiv K^2 B_{(3)}
 \equiv -\tfrac12 K^2 Z(3)^2
 \pmod{\mathcal V_6^{[1]}} .
\]
The first assertion now gives the equivalence.
\end{proof}

\section*{Acknowledgements}
\noindent\textbf{Use of artificial intelligence.}
The author used OpenAI Codex (GPT-6) to help search the literature, develop and check the mathematical arguments, carry out exact calculations with rational numbers, and prepare the English text and \LaTeX{} source. The author takes full responsibility for the content of this paper.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}

\begin{thebibliography}{99}
\raggedright
\bibitem{BF} K. Behrend and B. Fantechi, \emph{The intrinsic normal cone}, Invent. Math. \textbf{128} (1997), 45--88. \ax{alg-geom/9601010v1}.
\bibitem{DI} I. V. Dolgachev and V. A. Iskovskikh,
\emph{Finite subgroups of the plane Cremona group}, in \emph{Algebra, Arithmetic, and Geometry}, Vol.~I, Progr. Math. \textbf{269} (2009), 443--548.
\href{https://math.nyu.edu/~tschinke/.manin/final/dolgachev/dolgachev.pdf}{Authors' manuscript}.
\bibitem{GP} T. Graber and R. Pandharipande,
\emph{Localization of virtual classes}, Invent. Math. \textbf{135} (1999), 487--518. \ax{alg-geom/9708001v2}.
\bibitem{HT} D. Huybrechts and R. P. Thomas, \emph{Deformation-obstruction theory for complexes via Atiyah and Kodaira--Spencer classes}, Math. Ann. \textbf{346} (2010), 545--569. Erratum, Math. Ann. \textbf{358} (2014), 561--563. \ax{0805.3527v2}.
\bibitem{MNOP1} D. Maulik, N. Nekrasov, A. Okounkov and R. Pandharipande,
\emph{Gromov--Witten theory and Donaldson--Thomas theory, I}, Compos. Math. \textbf{142} (2006), 1263--1285. \ax{math/0312059v3}.
\bibitem{MNOP2} D. Maulik, N. Nekrasov, A. Okounkov and R. Pandharipande,
\emph{Gromov--Witten theory and Donaldson--Thomas theory, II}, Compos. Math. \textbf{142} (2006), 1286--1304. \ax{math/0406092v2}.
\bibitem{N} D. Nesterov,
\emph{Hilbert schemes of points and Fulton--MacPherson compactifications}, \ax{2501.08269v1} (2025).
\bibitem{Ob} A. Oblomkov, \emph{EGL formula for DT/PT theory of local curves}, \ax{1901.03014v1} (2019).
\bibitem{O} A. Okounkov, \emph{Hilbert schemes and multiple $q$-zeta values}, Funct. Anal. Appl. \textbf{48} (2014), 138--144. \ax{1404.3873v1}.
\bibitem{P} D. Petersen, \emph{The Chow ring of a Fulton--MacPherson compactification}, Michigan Math. J. \textbf{66} (2017), 195--202. \ax{1506.05878v1}.
\bibitem{R} A. T. Ricolfi, \emph{The equivariant Atiyah class}, C. R. Math. Acad. Sci. Paris \textbf{359} (2021), 257--282. \ax{2003.05440v1}.
\end{thebibliography}
\end{document}